\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow}
\usepackage{graphicx}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Math Exposes How One RNA Shape Can Fake Several States},pdfauthor={Dave Goel}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{openq}{Open Question}[section]
\newtheorem{conj}{Conjecture}[section]

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Kdnn}{\mathcal{K}_{\mathrm{DNN}}}
\newcommand{\Fdnn}{\mathcal{F}_{\mathrm{DNN}}}
\newcommand{\Kdose}{\mathcal{K}_{\mathrm{dose}}}
\newcommand{\Pdelta}{\mathcal{P}_{\delta}}
\newcommand{\dTV}{d_{\mathrm{TV}}}
\newcommand{\Surv}{\mathcal{S}}

\title[How One RNA Shape Can Fake Several States]{Math Exposes How One RNA Shape Can Fake Several States}

\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25327592}{December 17, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/IONAG.GUDQY}{mathpreprints.org/IONAG.GUDQY}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Single-molecule chemical probing of RNA (DMS-MaPseq and SHAPE-MaP) is widely used to detect alternative RNA conformations, but three effects can make one rigid structure look like several (variation of reagent dose between molecules, background errors masked by chemical adducts, and archival removal of reads with fewer than two mutations), and pairwise statistics cannot tell how much of each state is present. We prove that every rigid structure, under any dose distribution and any multiplicative reverse-transcription read-through, has a covariance matrix in an explicit doubly nonnegative cone, and we give strong-duality semidefinite tests calibrated over joint confidence boxes. An exact survival-ratio inversion removes arbitrarily correlated post-reverse-transcription background errors. At fixed dose, archival read filtering forces strictly negative covariances whenever at least three sites react, and leave-two-out conditioning restores nonnegativity. We also prove a Laplace-transform obstruction that separates local unfolding from dose variation, show that pairwise data cannot pin down a two-state population fraction, and give a scale-free third-order invariant that recovers the two-state occupancy at uniform dose up to relabeling, a rank-one sign test, and design rules for multi-reagent probing. In 100 hostile rigid-structure simulations the tests make no false calls, while standard two-component mixture fitting reports a spurious second state in all 40 cases tested. On public data they flag heterogeneity in all 11 treated adenine-riboswitch libraries analyzed and in HIV-1 RRE RNA in living T cells. Across 133 deep windows from five transcriptome-wide archives, leave-two-out conditioning cuts flagged windows from 123 to 34, of which 29 lie in one ATP-depleted human sample whose cause remains unresolved.\footnotemark[2]
\end{abstract}
\footnotetext[1]{Public chronology (UTC; \href{https://mathpreprints.org/IONAG.GUDQY}{mathpreprints.org/IONAG.GUDQY} and \href{https://github.com/david44hello/paper_rna-ensemble-shape-cone/tree/main/timestamps}{timestamp proofs}): \\
$\bullet$ \textbf{2026-12-17, 22:08 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25327592}{doi:10.5281/zenodo.25327592} (latest \href{https://doi.org/10.5281/zenodo.25327591}{25327591}) \textperiodcentered{} \href{https://github.com/david44hello/paper_rna-ensemble-shape-cone/tree/v1}{GitHub v1} \\
$\bullet$ \textbf{2026-12-23, 11:35 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25457067}{doi:10.5281/zenodo.25457067} \textperiodcentered{} \href{https://github.com/david44hello/paper_rna-ensemble-shape-cone/tree/v2}{GitHub v2} \\
$\bullet$ \textbf{2026-12-26, 18:10 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25663225}{doi:10.5281/zenodo.25663225} \textperiodcentered{} \href{https://github.com/david44hello/paper_rna-ensemble-shape-cone/tree/v3}{GitHub v3}}
\footnotetext[2]{Lean~4 source: \url{https://github.com/david44hello/paper_rna-ensemble-shape-cone/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}
\label{sec:intro}

Structured RNAs---including bacterial riboswitches, viral regulatory elements, spliceosomal assemblies, and human long noncoding RNAs---routinely interconvert among two or more functional conformations to regulate transcription, translation, splicing, and viral packaging~\cite{olson2022discovery,tomezsko2020determination,borovska2026identification}. Single-molecule correlated chemical probing technologies, notably SHAPE-MaP~\cite{siegfried2014rna}, RING-MaP~\cite{homan2014single}, DMS-MaPseq~\cite{zubradt2017dms}, and four-base 2A3 probing~\cite{marinus2021novel}, record multiple chemical adducts simultaneously on individual RNA molecules as reverse-transcription (RT) mutations within sequencing reads. By clustering correlated mutation patterns with finite Bernoulli mixture expectation--maximization (EM) or spectral clustering---as implemented in DREEM~\cite{tomezsko2020determination}, DRACO~\cite{morandi2021genome}, DANCE-MaP~\cite{olson2022discovery}, and related pipelines~\cite{lan2022secondary,tan2024fingerprinting,hall2025template}---researchers aim to separate coexisting RNA conformations and quantify their equilibrium populations.

Despite rapid experimental adoption, recent biophysical and empirical analyses have exposed fundamental identifiability cracks in current single-molecule deconvolution~\cite{arnold2025investigating,borovska2026identification}. Varying chemical reagent concentration directly shifts inferred cluster weights and can even manufacture spurious subpopulations---for instance, changing NMIA concentration splits HIV-1 RRE into two clusters at $2.5\,\mathrm{mM}$ versus three clusters at $5.0\,\mathrm{mM}$~\cite{arnold2025investigating}. More broadly, four distinct mathematical obstructions confound existing single-molecule probing pipelines:

\begin{enumerate}
\item \textbf{Cell-to-cell and molecule-to-molecule reagent dose heterogeneity.} Inside living cells (and under inhomogeneous mixing or PCR overdispersion \textit{in vitro}), individual RNA molecules experience widely varying effective chemical dose $D_r \sim \nu$. Standard finite product-Bernoulli mixture EM assumes conditionally independent mutations within each state at a fixed reactivity vector; on multi-site RNAs ($L \ge 2$ reactive sites), whenever $\nu$ is overdispersed or bimodal, product-Bernoulli EM can split a \emph{single rigid RNA structure} into $K \ge 2$ apparent ``alternative conformations'' with large apparent Bayesian Information Criterion ($\Delta\mathrm{BIC}$) support.
\item \textbf{Multiplicative masking of correlated untreated background errors.} Existing pipelines~\cite{busan2018accurate,incarnato2018rna,olson2022discovery} correct untreated background sequencing and RT errors primarily through marginal per-nucleotide subtraction. Because an observed mutation occurs whenever \emph{either} a chemical adduct \emph{or} a background error is present, $Y_i = \max(X_i^{\mathrm{chem}}, E_i)$, chemical modification multiplicatively masks background errors. Naive linear subtraction is biased whenever $p_i^{\mathrm{obs}}$ is non-negligible, and testing raw treated covariances without joint background-error deconvolution allows weak negative background correlations ($C_{ij}^{\mathrm{untr}} \sim -5\times 10^{-5}$) to produce massive false rejections at deep coverage.
\item \textbf{Left-truncation negative association in archival mutation maps.} To reduce disk footprint and focus on multi-hit reads, standard genome-scale mutation-map archives (such as public DRACO \texttt{.mm} files~\cite{morandi2021genome,borovska2026identification}) discard all reads carrying $0$ or $1$ mutations, retaining strictly $\sum_\ell X_\ell \ge 2$. As we prove below, conditioning independent binary sites on $\sum_\ell X_\ell \ge 2$ creates strictly negative covariance across \emph{every} pair of sites in a fixed-dose rigid RNA with $L \ge 3$ reactive positions, severely confounding raw correlation analyses unless debiased.
\item \textbf{Pairwise reactivity-blindness and uncalibrated free energies.} Even for an ideal two-state switch with zero dose spread, the mean profile $\bar{\mathbf{p}}$ and the entire off-diagonal covariance matrix $C_{ij}^{\mathrm{chem}} = w(1-w)\Delta_i\Delta_j$ cannot uniquely determine the population fraction $w$ or folding free energy $\Delta G = -RT\ln(w/(1-w))$: rescaling $\boldsymbol{\Delta} \mapsto \sqrt{w(1-w)/(w'(1-w'))}\,\boldsymbol{\Delta}$ leaves all first- and second-order statistics identically unchanged.
\end{enumerate}

In this work, we develop a model-free convex-conic and higher-order tensor diagnostic framework that addresses all four obstructions at the population level without assuming a parametric number of states, secondary-structure folding model, or reagent calibration curve, while transparently delimiting finite-sample, background-matching, and alignment-selection boundaries in live datasets. Our contributions span four theoretical pillars and five multi-kingdom experimental benchmarks:

\begin{itemize}
\item \textbf{Pillar I (Theorems~\ref{thm:1a}--\ref{thm:1d}):} We prove that every single rigid RNA structure under arbitrary nonnegative dose distribution $\nu(d)$ and arbitrary multiplicative RT read-through survival $q_i \in (0,1]$ generates a latent chemical covariance matrix inside the variance-capped doubly nonnegative convex feasible set $\Fdnn(p^{\mathrm{chem}}) \subseteq \Kdnn$ (Theorem~\ref{thm:1a}), yielding strong-duality SDP witnesses calibrated over any valid simultaneous joint confidence box $\mathcal{B}_{\mathrm{joint}}(\alpha)$ for $(p^{\mathrm{chem}}, C_{\Pdelta}^{\mathrm{chem}})$ alongside an explicit RT-truncation boundary lemma for hard mutation caps (Theorem~\ref{thm:1b}). We derive an all-order multiplicative-masking survival-ratio inversion recovering bias-free population chemical moments $M_S^{\mathrm{chem}}$, second-order covariances $C_{ij}^{\mathrm{chem}}$, and third-order cumulants $T_{ijk}^{\mathrm{chem}}$ under arbitrarily correlated post-RT background errors $E$, paired with denominator-propagated total-variation perturbation bounds for pre-RT lesions (Theorem~\ref{thm:1c}). Finally, we prove exact finite-$L$ ($L \ge 3$) strict negative bias under fixed-dose archival left-truncation ($\sum_\ell X_\ell \ge 2$) alongside its exact fixed-$\lambda$ Poisson limit and diffuse small-$\lambda$ asymptotic, and derive Leave-Two-Out (L2O) conditioning on $M_{-ij} \ge 2$ that restores dose- and RT-dropoff-immune entrywise FKG nonnegativity from pre-filtered archives (Theorem~\ref{thm:1d}).
\item \textbf{Pillar II (Theorem~\ref{thm:2}):} To separate comonotone localized domain unfolding (which preserves positive covariances and lies inside $\Kdnn$) from global cell-to-cell dose heterogeneity, we establish a Laplace-frailty survival-function identity $\Kdose$ on $(a,1]$ ($a = \nu(\{0\}) < 1$) with zero-parameter isoreactivity monotonicity, finite-RT-dropoff envelopes, and a bounded-support Lipschitz grid-discretization bound.
\item \textbf{Pillar III (Theorems~\ref{thm:3a}--\ref{thm:3b}, Corollaries~\ref{cor:3c}--\ref{cor:3d}):} We characterize the continuous one-parameter family of pairwise reactivity-blindness twins (Theorem~\ref{thm:3a}), adapt the classical binary-tripod third-cumulant occupancy identity~\cite{zwiernik2012tree} to background-inverted three-block RNA probing as $\Gamma = Q_{ABC}^2/(Q_{AB}Q_{AC}Q_{BC}) = (1-2w_{\mathrm{surv}})^2/(w_{\mathrm{surv}}(1-w_{\mathrm{surv}}))$ with $50/50$ sample splitting (Theorem~\ref{thm:3b}), prove a linear-dose H\"older dispersion bound $\kappa_{\mathrm{dose}} = (\E[D^3])^2/(\E[D^2])^3 \ge 1$ for mean-orthogonal weights (Corollary~\ref{cor:3c}), and establish a sign obstruction: $Q_{AB}Q_{AC}Q_{BC} < 0$ excludes every positive rank-one form $C_{ij} = w(1-w)\Delta_i\Delta_j$ ($i \neq j$) (Corollary~\ref{cor:3d}).
\item \textbf{Pillar IV (Theorem~\ref{thm:4}):} We derive an analytical RT-thinned binomial surrogate for the optimal per-base chemical modification rate balancing triple-cumulant SNR against RT read-through survival and hard mutation truncation, distinguishing the fixed-per-base-rate regime ($\beta^{3/2}$ SNR / $\beta^3$ depth gain for four-base probing) from the saturated total-hit-budget AM--GM block-balancing regime.
\item \textbf{Multi-kingdom experimental benchmarks:} We evaluate the framework across hostile synthetic controls and live public single-molecule datasets spanning bacterial riboswitches (\textit{V.~vulnificus} \textit{add} adenine titration and mutants~\cite{olson2022discovery}; \textit{L.~monocytogenes} SAM-I probed with four-base 1M7 SHAPE-MaP~\cite{hall2025template}), human viral RNAs (HIV-1 RRE in living human CD4$^+$ T cells, intact virions, \textit{in vitro} transcripts, and engineered variants~\cite{tomezsko2020determination}), and $37{,}929$ bacterial and human transcripts across five \textit{in vitro}/\textit{in vivo} DRACO archives~\cite{borovska2026identification}, corroborated by a second independent software implementation (re-run on a second host and included in the replay archive deposited with this paper) and public RCSB PDB crystal structures~\cite{serganov2004structural,zhang2014dramatic,stagno2017structures,jayaraman2014rna,jones2022crystal}.
\end{itemize}

\subsection*{Summary of empirical findings}
Across a $100$-trial hostile single-structure simulation suite, our framework achieves $0/60$ post-RT and $0/40$ pre-RT false positives where full-read converged two-component product-Bernoulli EM produces $40/40$ ($100.0\%$) false positives ($\Delta\mathrm{BIC}>400$, median $6{,}037.7$) and uncorrected background SDP fails $86/86$ optimal-status trials; in a separate $50$-trial binary-read null suite incorporating near-zero boundary sites, empirical false-positive rates are $1/50$ ($2\%$) at $\alpha=0.05$ and $0/50$ ($0\%$) at $\alpha=0.01$ for Orthant ($0/50$ at both levels for $\Fdnn$ SDP). Across three kingdoms and both DMS-MaPseq and four-base 1M7 SHAPE-MaP---using an ungapped anchor- and mismatch-bounded parser verified to reject synthetic single- and wide compensating-indel fixtures ($0/3$ accepted) alongside raw integer count pooling and common full-active-site SDP support---all $6$ distinct untreated FASTQ libraries ($9$ split-half panel evaluations across three studies) pass as null (nominal tail scores $p = 0.767$--$1.000$), while live heterogeneity diagnostics (with diagonal variance caps $\mathbf{u}$ and $\frac{1}{4}$ verified non-binding across every treated library so every live conic score equals the entrywise orthant statistic, $t^*(\mathbf{u}) = t^*(\frac{1}{4}) = t^*(\infty) = Z_{\mathrm{orth}}$, per Remark~\ref{rem:psd_vs_orthant}) yield four primary findings: (1) on shallow-reactivity ($0.93\%$ max) four-base 1M7 SHAPE-MaP of the \textit{Listeria monocytogenes} SAM-I riboswitch (unknown ground-truth multiplicity), conic and orthant $L_\infty$ statistics remain non-significant ($2.61\sigma$, $p_{\mathrm{orth}}=0.260$, $p_{\mathrm{SDP}}=0.508$, SOCP-$L_2 = 9.4, p=0.292$; second implementation $L_\infty$ non-exceedance $2.10\sigma$, $p_{\mathrm{orth}}=0.519$, $p_{\mathrm{SDP}}=0.897$, distinct from its nominal $L_2$ score $p=0.036$) whereas full-read converged two-component EM returns $\Delta\mathrm{BIC}=2{,}277.3$; (2) on the \textit{Vibrio vulnificus} \textit{add} adenine riboswitch across $8$ wild-type titration libraries ($0$--$500\,\mu\mathrm{M}$ adenine, $30\,^\circ\mathrm{C}$) and $3$ engineered multi-state mutant libraries, anchor-filtered reads exhibit a minimal pre-analysis mismatch-cap tail ($0.00\%$--$0.01\%$ rejected) and yield conic switching detections across all $11/11$ treated libraries ($5.93\sigma$--$11.66\sigma$, $p=0.0010$, diagonal caps non-binding), while fail-closed $50/50$ joint-support mean-orthogonal third-order $Q_3$ sits at the shot-noise floor ($|Z| \le 2.9\sigma$, $\min\mathrm{BZ} \le 1.7\sigma$, per-fold joint supports $20{,}007$--$57{,}031$, max training projection residual $\le 1.7\times 10^{-17}$), consistent with Theorem~\ref{thm:4}'s multi-reagent influence-function SNR benchmark; (3) on HIV-1 Rev-response element (RRE) RNAs (shared \textit{in vitro} untreated control; diagonal caps non-binding on both implementations), the framework flags $(\mathrm{C}136,\mathrm{A}155)$ in living human CD4$^+$ T cells ($18.68\sigma$, second biological replicate $17.93\sigma$; full-read EM $\Delta\mathrm{BIC}=1{,}123.0$) and in intact virions ($4.33\sigma$, $p=0.003$--$0.005$, direct pair $Z=+5.04\sigma$, where full-read converged EM returns only $\Delta\mathrm{BIC}=13.2$) while finding that the focal negative covariance at unmutated $(\mathrm{C}136,\mathrm{A}155)$ is not resolved in the 4-stem-stabilized variant \texttt{RREmutB} ($C = +0.00007 \pm 0.00011$, $95\%$ normal-reference interval $[-0.00015, +0.00028]$; shift vs.\ CD4$^+$ Rep1 $\Delta C = +0.00279 \pm 0.00018$, $Z = +15.89\sigma$); and (4) across $133$ QC-passing windows among the $50$ deepest candidate transcripts per archive ($37{,}929$ scanned transcripts across five bacterial and human DRACO archives with verified \texttt{[mmeof]} terminators, deterministic transcript read-stride thinning $\max(1,\lfloor N_{\mathrm{tx}}/120{,}000\rfloor)$, observed read mutation counts $m \in [2, 18]$, $0/133{,}000$ undefined bootstrap resamples under an all-$K$-block support guard, and $133/133$ converged window-full EM fits---explicitly noting that the source study pre-filtered all five archives at an upstream $10\%$ read-level edit-rate upper cutoff, so applying the lower-only L2O gate yields lower-truncation-adjusted contrasts within a $10\%$-filtered population rather than certified upper-cap-free null rejections), raw left-truncation flags $123/133$ ($92.5\%$) windows above $5\sigma$, whereas lower-L2O conditioning reduces focal $L_\infty$ exceedance ($Z>5\sigma$, nominal tail score $p\le 0.005$) to $0/13$ ($0.0\%$, vs.\ $3/13$ converged window-full EM $\Delta\mathrm{BIC}>400$) in deproteinized \textit{in vitro} \textit{E.~coli}, $1/27$ ($3.7\%$, vs.\ $6/27$ EM) in \textit{E.~coli} $37\,^\circ\mathrm{C}$, $2/34$ ($5.9\%$, vs.\ $21/34$ EM, $15/21$ L2O-unrejected) in standard HEK293, $2/21$ ($9.5\%$) in cold-shock \textit{E.~coli} $10\,^\circ\mathrm{C}$, and $29/38$ ($76.3\%$) in ATP-depleted HEK293 (alongside $43/133$ aggregate $L_2$ exceedances: $5/95$ across non-ATP-depleted archives vs.\ $38/38$ under ATP depletion); on $24$ matched-depth locked-pair HEK293 transcripts, L2O $Z_\infty$ rises upon ATP depletion on $23/24$ transcripts (descriptive paired Wilcoxon $p=2.38\times 10^{-7}$), while in the per-condition window receipts (prior to final depth-matching) the retained-read $m\ge 4$ fraction ($N_{m\ge 4}/N_{\mathrm{span}}$) also rises on $23/24$ transcripts (median $28.0\% \to 34.2\%$), leaving conformational attribution unresolved alongside the documented upstream $10\%$ edit-rate cap.

\section{Probabilistic Model and Notation}
\label{sec:model}

Consider a full-length RNA transcript (or amplicon) of length $L$ probed at single-molecule resolution, yielding $N$ treated binary mutation-map reads $Y^{(r)} \in \{0,1\}^L$ ($r=1,\dots,N$) and $N_{\mathrm{untr}}$ untreated control reads $E^{(r)} \in \{0,1\}^L$. To exclude short-range reverse-transcriptase steric occlusion and local deletion ambiguity, fix a genomic separation $\delta \ge 1$ (standard $\delta = 10\,\mathrm{nt}$~\cite{homan2014single,olson2022discovery}) and define the far-pair index set
\[
  \Pdelta := \{(i,j) : 1 \le i < j \le L,\; |i - j| > \delta\}.
\]

\begin{definition}[Single-Structure Heterogeneous-Dose Null $\mathcal{H}_0$]
\label{def:h0}
Under $\mathcal{H}_0$, every probed RNA molecule adopts a single fixed structure with intrinsic per-base chemical modification rates $k_1,\dots,k_L \ge 0$ and experiences an arbitrary unknown scalar effective reagent dose $D_r \sim \nu$, where $\nu$ is any Borel probability measure on $[0,\infty)$. Conditional on $D_r = d$, true chemical adducts are independent across positions with $X_i^{\mathrm{chem}} \mid D_r = d \sim \operatorname{Bern}(r_i(d))$ and $r_i(d) := 1 - e^{-k_i d}$. Each adduct at site $i$ independently permits reverse-transcriptase read-through with probability $q_i \in (0, 1]$, so the binary full-length read-survival event $\Surv \in \{0,1\}$ satisfies $\Prob(\Surv = 1 \mid X^{\mathrm{chem}}) = \prod_{i=1}^L q_i^{X_i^{\mathrm{chem}}}$. Finally, an arbitrary (possibly negatively or higher-order correlated) background sequencing/alignment/RT error vector $E \in \{0,1\}^L$ combines with $X^{\mathrm{chem}}$ via multiplicative masking:
\begin{equation}
  Y_i = \max\!\big(X_i^{\mathrm{chem}}, E_i\big)
  \quad\Longleftrightarrow\quad
  1 - Y_i = \big(1 - X_i^{\mathrm{chem}}\big)(1 - E_i).
  \label{eq:masking}
\end{equation}
\end{definition}

Set $U_i := 1 - Y_i$, $R_i := 1 - X_i^{\mathrm{chem}}$, and $V_i := 1 - E_i$. For any index subset $S \subseteq \{1,\dots,L\}$, denote the joint zero-mutation (survival) probabilities conditional on read survival by
\[
  P_{0\cdots 0}^{\mathrm{obs}}(S) := \E\!\left[\prod_{i\in S} U_i \,\Big|\, \Surv = 1\right],
  \qquad
  P_{0\cdots 0}^{\mathrm{untr}}(S) := \E\!\left[\prod_{i\in S} V_i \,\Big|\, \Surv = 1\right].
\]
Define the doubly nonnegative semidefinite \emph{cone}~\cite{berman2003completely}
\[
  \Kdnn := \Big\{\Sigma \in \mathbb{S}^L : \Sigma \succeq 0,\;\; \Sigma_{ij} \ge 0\;\;\forall\, i,j\Big\},
\]
and, for any vector of positive diagonal upper bounds $\mathbf{u} = (u_1,\dots,u_L) \in (0,\infty)^L$, the \emph{variance-capped doubly nonnegative convex feasible set}
\[
  \Fdnn(\mathbf{u}) := \Big\{\Sigma \in \Kdnn : \Sigma_{ii} \le u_i\;\;\forall\, i\Big\}.
\]
For a vector of probabilities $p \in [0,1]^L$, we write $\Fdnn(p) := \{\Sigma \in \Kdnn : \Sigma_{ii} \le p_i(1-p_i)\;\forall i\}$.

\section{Mathematical Framework and Proofs}
\label{sec:theory}

\noindent\emph{Indexing note:} For cross-referencing the companion reproduction scripts and logs, Theorems~\ref{thm:1a}, \ref{thm:1b}, \ref{thm:1c}, \ref{thm:1d}, \ref{thm:2}, \ref{thm:3a}, \ref{thm:3b}, Corollaries~\ref{cor:3c}--\ref{cor:3d}, and Theorem~\ref{thm:4} correspond respectively to pillar labels \texttt{1A}, \texttt{1B}, \texttt{1C}, \texttt{1D}, \texttt{2}, \texttt{3A}, \texttt{3B}, \texttt{3C}--\texttt{3D}, and \texttt{4} (mapping table in the archive \texttt{README.md}).

\subsection{Pillar I: Dose-, RT-Dropoff-, Background-, and Truncation-Immune Conic Obstructions}

\begin{theorem}[Exact Dose- and Multiplicative-RT-Dropoff-Immune FKG/DNN Containment]
\label{thm:1a}
Under the single-structure null $\mathcal{H}_0$ with arbitrary nonnegative dose measure $\nu$ on $[0,\infty)$, arbitrary intrinsic rates $k_1,\dots,k_L \ge 0$, and arbitrary multiplicative RT read-through survival $q_1,\dots,q_L \in (0,1]$, let $p_i^{\mathrm{chem}} := \Prob(X_i^{\mathrm{chem}}=1 \mid \Surv=1)$ and $C_{ij}^{\mathrm{chem}} := \Cov(X_i^{\mathrm{chem}}, X_j^{\mathrm{chem}} \mid \Surv=1)$ ($i\neq j$). Then there exists a latent matrix $\Sigma \in \Fdnn(p^{\mathrm{chem}}) \subseteq \Kdnn$ such that $\Sigma_{ij} = C_{ij}^{\mathrm{chem}}$ for every distinct pair $i \neq j$.
\end{theorem}

\begin{proof}
Conditional on $D=d$, the coordinates $X_i^{\mathrm{chem}} \sim \operatorname{Bern}(r_i(d))$ are mutually independent. Conditioning on multiplicative read survival $\Surv = 1$ with $\Prob(\Surv=1 \mid X^{\mathrm{chem}}) = \prod_{i=1}^L q_i^{X_i^{\mathrm{chem}}}$ (survival depends on the dose only through $X^{\mathrm{chem}}$) yields the factorized conditional mass function
\[
  \Prob(X^{\mathrm{chem}} = x \mid D=d, \Surv=1)
  = \frac{\prod_{i=1}^L [q_i r_i(d)]^{x_i}[1-r_i(d)]^{1-x_i}}{\prod_{i=1}^L [1-(1-q_i)r_i(d)]}
  = \prod_{i=1}^L \tilde{r}_i(d)^{x_i}\big(1-\tilde{r}_i(d)\big)^{1-x_i},
\]
where $\tilde{r}_i(d) := \frac{q_i r_i(d)}{1-(1-q_i)r_i(d)} \in [0,1]$. By Bayes' rule, the survival-conditioned dose measure
\[
  d\tilde{\nu}(d) := \frac{\prod_{i=1}^L [1-(1-q_i)r_i(d)]}{\int_0^\infty \prod_{i=1}^L [1-(1-q_i)r_i(u)]\,d\nu(u)}\,d\nu(d)
\]
is a strictly positive reweighting of $d\nu$ since $1-(1-q_i)r_i(d) \ge q_i > 0$, hence a valid Borel probability measure on $[0,\infty)$. Differentiating gives $\frac{d\tilde{r}_i}{dr_i} = \frac{q_i}{[1-(1-q_i)r_i]^2} > 0$ and $\frac{dr_i}{dd} = k_i e^{-k_i d} \ge 0$, so every $d \mapsto \tilde{r}_i(d)$ is monotone non-decreasing on $[0,\infty)$. By the Law of Total Covariance and conditional independence given $(D, \Surv=1)$, for all $i \neq j$,
\[
  C_{ij}^{\mathrm{chem}} = \Cov_{\tilde{\nu}}\!\big(\tilde{r}_i(D), \tilde{r}_j(D)\big) =: \Sigma_{ij}.
\]
Setting $\Sigma_{ii} := \Var_{\tilde{\nu}}(\tilde{r}_i(D))$ yields a symmetric Gram covariance matrix $\Sigma = \Cov_{\tilde{\nu}}(\tilde{\mathbf{r}}(D)) \succeq 0$. Because every $\tilde{r}_i$ is non-decreasing in the one-dimensional scalar $D$, classical monotone association~\cite{esary1967association,fortuin1971correlation} implies $\Sigma_{ij} = \frac{1}{2}\iint (\tilde{r}_i(d)-\tilde{r}_i(d'))(\tilde{r}_j(d)-\tilde{r}_j(d'))\,d\tilde{\nu}(d)\,d\tilde{\nu}(d') \ge 0$ for all $i,j$. Finally, $\tilde{r}_i(d) \in [0,1]$ gives $\Sigma_{ii} = \E_{\tilde{\nu}}[\tilde{r}_i^2] - (p_i^{\mathrm{chem}})^2 \le \E_{\tilde{\nu}}[\tilde{r}_i] - (p_i^{\mathrm{chem}})^2 = p_i^{\mathrm{chem}}(1-p_i^{\mathrm{chem}})$, so $\Sigma \in \Fdnn(p^{\mathrm{chem}}) \subseteq \Kdnn$.
\end{proof}

\begin{theorem}[Strong Duality, Joint Confidence-Region Calibration, and RT-Truncation Boundary Lemma]
\label{thm:1b}
Let $(\hat{p}, \hat{C}_{\Pdelta})$ be empirical estimates with positive standard errors $\sigma_{p,i} > 0$ and $\sigma_{ij} > 0$ over active sites $i \in \{1,\dots,L\}$ and far pairs $(i,j)\in\Pdelta$.
\begin{enumerate}
\item \emph{Farkas dual SDP certificate and joint confidence-region calibration:} For any positive upper diagonal caps $\mathbf{u} = (u_1,\dots,u_L) \in (0,\infty)^L$, the minimum-violation semidefinite program
\begin{equation}
  t^*(\mathbf{u}) := \inf_{t \ge 0,\; \Sigma \in \Fdnn(\mathbf{u})}
  \Big\{ t : |\Sigma_{ij} - \hat{C}_{ij}| \le t\,\sigma_{ij}\;\;\forall (i,j)\in\Pdelta \Big\}
  \label{eq:sdp}
\end{equation}
satisfies Slater's condition~\cite{boyd2004convex} (for $\Sigma = \epsilon I + \epsilon\mathbf{1}\mathbf{1}^\top$ with $0 < 2\epsilon < \min_i u_i$ and large $t$), and since $\Fdnn(\mathbf{u})$ is compact, the infimum is attained (a minimum) and strong duality is exact: every optimal dual $(Y, W, \boldsymbol{\lambda}, \mathbf{w}^+, \mathbf{w}^-)$ with $Y \succeq 0$, $W \ge 0$, $\boldsymbol{\lambda} \ge 0$, $\mathbf{w}^\pm \ge 0$, $\sum_{(i,j)\in\Pdelta}\sigma_{ij}(w_{ij}^++w_{ij}^-)\le 1$ (with equality whenever $t^*(\mathbf{u}) > 0$, while the all-zero dual is optimal when $t^*(\mathbf{u}) = 0$), and $Y + W - \diag(\boldsymbol{\lambda}) + \frac{1}{2}\sum_{(i,j)\in\Pdelta}(w_{ij}^--w_{ij}^+)(E_{ij}+E_{ji}) = 0$ satisfies $t^*(\mathbf{u}) = \sum_{(i,j)\in\Pdelta}(w_{ij}^--w_{ij}^+)\hat{C}_{ij} - \sum_{i=1}^L \lambda_i u_i$. Now let
\[
  \mathcal{B}_{\mathrm{joint}}(\alpha) := \Big\{(p, C) : |C_{ij} - \hat{C}_{ij}| \le z_{\mathrm{joint}}(\alpha)\,\sigma_{ij}\;\forall(i,j)\in\Pdelta,\;\; |p_i - \hat{p}_i| \le z_{\mathrm{joint}}(\alpha)\,\sigma_{p,i}\;\forall i\Big\}
\]
be a simultaneous $(1-\alpha)$ joint confidence box for $(p^{\mathrm{chem}}, C_{\Pdelta}^{\mathrm{chem}})$, and define the simultaneous upper confidence diagonal caps
\begin{equation}
  u_i(\alpha) := \max_{p \in [\hat{p}_i - z_{\mathrm{joint}}(\alpha)\sigma_{p,i},\;\; \hat{p}_i + z_{\mathrm{joint}}(\alpha)\sigma_{p,i}] \,\cap\, [0,1]} p(1-p)
  \label{eq:ucap}
\end{equation}
(strictly positive whenever the clipped interval $[\hat{p}_i - z_{\mathrm{joint}}(\alpha)\sigma_{p,i},\; \hat{p}_i + z_{\mathrm{joint}}(\alpha)\sigma_{p,i}] \cap [0,1]$ has positive length---which holds for every $\hat{p}_i \in [0,1]$ with $\sigma_{p,i} > 0$ and $z_{\mathrm{joint}}(\alpha) > 0$, and on the coverage event $\mathcal{E}(\alpha)$ for every interior $p_i^{\mathrm{chem}} \in (0,1)$; if the intersection is a singleton $\{0\}$ or $\{1\}$, then $u_i(\alpha) = 0$, and if empty, $\mathcal{B}_{\mathrm{joint}}(\alpha)$ already excludes all valid $p\in[0,1]^L$). Then under $\mathcal{H}_0$, whenever $\Prob((p^{\mathrm{chem}}, C_{\Pdelta}^{\mathrm{chem}}) \in \mathcal{B}_{\mathrm{joint}}(\alpha)) \ge 1 - \alpha$, observing $t^*(\mathbf{u}(\alpha)) > z_{\mathrm{joint}}(\alpha)$ certifies that no $(p, C) \in \mathcal{B}_{\mathrm{joint}}(\alpha)$ admits a representation in $\Fdnn(p)$, with familywise Type-I error $\Prob_{\mathcal{H}_0}(t^*(\mathbf{u}(\alpha)) > z_{\mathrm{joint}}(\alpha)) \le \alpha$. Note that if the caps $\mathbf{u}(\alpha_0)$ are held fixed at a single level $\alpha_0$ (e.g.\ $\alpha_0 = 0.01$) and $t^*(\mathbf{u}(\alpha_0))$ is compared against another quantile $z_{\mathrm{joint}}(\alpha')$, the union bound guarantees only $\Prob_{\mathcal{H}_0}(t^*(\mathbf{u}(\alpha_0)) > z_{\mathrm{joint}}(\alpha')) \le \alpha' + \alpha_0$. We therefore distinguish three nested conic feasible sets: the simultaneous-UCB set $\Fdnn(\mathbf{u}(\alpha))$, the universal Bernoulli-capped set $\Fdnn(\frac{1}{4}) := \{\Sigma \in \Kdnn : \Sigma_{ii} \le \frac{1}{4}\;\forall i\}$, and the true cap-free doubly nonnegative cone $\Kdnn$ ($u_i = \infty$, no diagonal cap); for both $\Fdnn(\frac{1}{4})$ and $\Kdnn$, the covariance box $|C_{ij}-\hat{C}_{ij}| \le z_{\mathrm{FWER,2s}}(\alpha')\sigma_{ij}$ applies directly at every level $\alpha'$. In parallel, testing strictly the nonnegative-orthant relaxation $\Sigma_{ij} \ge 0$ uses the one-sided statistics $Z_{\mathrm{orth}} = \max_{(i,j)\in\Pdelta}\max(0, -\hat{C}_{ij}/\sigma_{ij})$ and $Z_{L_2} = \|\max(0, -\hat{C}_{\Pdelta}/\sigma_{\Pdelta})\|_2$, matched one-to-one with one-sided negative-tail bootstrap quantiles.
\item \emph{Read-filter and RT-truncation boundary lemma:} Let $A$ be any specified read-filtering event with pre-filter discard probability $\tau := \Prob(A^c \mid \Surv=1) \in [0,1)$---for example, an observed-mismatch cap $A_{\mathrm{obs}} := \{\sum_{i=1}^L Y_i \le M_{\max}\}$ with $\tau_{\mathrm{obs}} := \Prob(A_{\mathrm{obs}}^c \mid \Surv=1)$, or a latent chemical cap $A_{\mathrm{chem}} := \{\sum_{i=1}^L X_i^{\mathrm{chem}} \le M_{\max}\}$ with $\tau_{\mathrm{chem}} := \Prob(A_{\mathrm{chem}}^c \mid \Surv=1)$. Under post-RT masking $Y_i = \max(X_i^{\mathrm{chem}}, E_i)$, pointwise dominance $X_i^{\mathrm{chem}} \le Y_i$ implies $\tau_{\mathrm{chem}} \le \tau_{\mathrm{obs}}$; note that $\tau_{\mathrm{chem}}$ is not directly observable from $Y$, while $\tau_{\mathrm{obs}}$ is directly measurable only from an unfiltered read stream (and in pre-filtered archives must be supplied from upstream rejection logs or an external upper bound). For any $[0,1]$-valued per-site indicators $X_i \in [0,1]$ (in particular $X_i^{\mathrm{chem}}$ under $A_{\mathrm{chem}}$ or $A_{\mathrm{obs}}$, or $Y_i$ under $A_{\mathrm{obs}}$), let $C_{ij}^{\mathrm{filt}} := \Cov(X_i, X_j \mid A, \Surv=1)$ and $p_i^{\mathrm{filt}} := \E[X_i \mid A, \Surv=1]$, and let $\Sigma \in \Fdnn(p)$ satisfy $\Sigma_{ij} = \Cov(X_i, X_j \mid \Surv=1)$ for $i \neq j$. Setting $\tilde{\Sigma} := (1-\tau)^{-1}\Sigma \succeq 0$ ($\tilde{\Sigma}\ge 0$, $\tilde{\Sigma}_{ii} \le p_i^{\mathrm{filt}}(1-p_i^{\mathrm{filt}}) + \tau/(1-\tau)$), every off-diagonal filtering distortion obeys
\begin{equation}
  \big|C_{ij}^{\mathrm{filt}} - \tilde{\Sigma}_{ij}\big| \;\le\; \frac{\tau(1+\tau)}{1-\tau}
  \qquad (\forall\, i \neq j).
  \label{eq:rt_trunc}
\end{equation}
Because \eqref{eq:rt_trunc} is an absolute bound of order $\tau$ whereas typical chemical covariances are of order $10^{-4}$--$10^{-2}$, the lemma is quantitatively informative only in low-truncation regimes ($\tau \lesssim 10^{-4}$).
\end{enumerate}
\end{theorem}

\begin{proof}
For Part~1, since $u_i > 0$ for all $i$, choosing $0 < \epsilon < \frac{1}{2}\min_i u_i$ gives $\Sigma = \epsilon I + \epsilon\mathbf{1}\mathbf{1}^\top \succ 0$ with strictly positive entries and $\Sigma_{ii} = 2\epsilon < u_i$, establishing Slater's condition and strong duality for \eqref{eq:sdp}. On the joint coverage event $\mathcal{E}(\alpha) := \{(p^{\mathrm{chem}}, C_{\Pdelta}^{\mathrm{chem}}) \in \mathcal{B}_{\mathrm{joint}}(\alpha)\}$, every active site obeys $p_i^{\mathrm{chem}}(1-p_i^{\mathrm{chem}}) \le u_i(\alpha)$ and every far pair obeys $|C_{ij}^{\mathrm{chem}} - \hat{C}_{ij}| \le z_{\mathrm{joint}}(\alpha)\sigma_{ij}$. Under $\mathcal{H}_0$, Theorem~\ref{thm:1a} supplies $\Sigma^{\mathrm{true}} \in \Fdnn(p^{\mathrm{chem}}) \subseteq \Fdnn(\mathbf{u}(\alpha))$ matching $C_{\Pdelta}^{\mathrm{chem}}$, so $(t, \Sigma) = (z_{\mathrm{joint}}(\alpha), \Sigma^{\mathrm{true}})$ is feasible in \eqref{eq:sdp} and $t^*(\mathbf{u}(\alpha)) \le z_{\mathrm{joint}}(\alpha)$. Hence $\Prob_{\mathcal{H}_0}(t^*(\mathbf{u}(\alpha)) > z_{\mathrm{joint}}(\alpha)) \le \Prob(\mathcal{E}(\alpha)^c) \le \alpha$. For fixed caps $\mathbf{u}(\alpha_0)$ evaluated at $z_{\mathrm{joint}}(\alpha')$, the union bound over $\{p^{\mathrm{chem}} \notin \mathcal{B}_p(\alpha_0)\} \cup \{C_{\Pdelta}^{\mathrm{chem}} \notin \mathcal{B}_C(\alpha')\}$ yields $\alpha_0 + \alpha'$. For Part~2, pointwise dominance $X_i^{\mathrm{chem}} \le \max(X_i^{\mathrm{chem}}, E_i) = Y_i$ yields $\sum_{i=1}^L X_i^{\mathrm{chem}} \le \sum_{i=1}^L Y_i$, hence $\tau_{\mathrm{chem}} \le \tau_{\mathrm{obs}}$. For any specified event $A$ with $\tau = \Prob(A^c \mid \Surv=1) < 1$ and any $X_i \in [0,1]$, let $u_i := X_i - p_i^{\mathrm{filt}} \in [-1,1]$ and $\Delta_i := \E[u_i \mid A^c, \Surv=1] \in [-1,1]$. By the Law of Total Covariance over $\{A, A^c\}$ conditional on $\Surv=1$,
\begin{align*}
  \Cov(X_i, X_j \mid \Surv=1)
  &= (1-\tau)C_{ij}^{\mathrm{filt}} + \tau\Cov(X_i, X_j \mid A^c, \Surv=1) + \tau(1-\tau)\Delta_i\Delta_j \\
  &= (1-\tau)C_{ij}^{\mathrm{filt}} + \tau\E[u_i u_j \mid A^c, \Surv=1] - \tau^2\Delta_i\Delta_j.
\end{align*}
Dividing by $(1-\tau)$ and bounding $|u_i u_j| \le 1$, $|\Delta_i\Delta_j| \le 1$ gives \eqref{eq:rt_trunc}. For the diagonal bound, because $\Sigma \in \Fdnn(p)$ obeys $\Sigma_{ii} \le p_i(1-p_i)$ directly (even for fractional $X_i \in [0,1]$), writing $a := p_i^{\mathrm{filt}} \in [0,1]$, $b := \E[X_i \mid A^c, \Surv=1] \in [0,1]$, and $p_i = (1-\tau)a + \tau b$ yields the exact identity $p_i(1-p_i) = (1-\tau)a(1-a) + \tau[b(1-b) + (1-\tau)(b-a)^2]$. Since $a \mapsto b(1-b) + (1-\tau)(b-a)^2$ is convex on $[0,1]$, its maximum at $a \in \{0,1\}$ is bounded by $\max(b-\tau b^2, (1-b)-\tau(1-b)^2) \le \max(b, 1-b) \le 1$, giving $\Sigma_{ii} \le (1-\tau)p_i^{\mathrm{filt}}(1-p_i^{\mathrm{filt}}) + \tau$ and hence $\tilde{\Sigma}_{ii} \le p_i^{\mathrm{filt}}(1-p_i^{\mathrm{filt}}) + \tau/(1-\tau)$.
\end{proof}

\begin{remark}[Population Containment, Non-Binding Caps, and Empirical Model-Specification Diagnostics]
\label{rem:psd_vs_orthant}
At the population level, any valid common-support binary random vector $X \in \{0,1\}^L$ automatically has positive-semidefinite covariance $\Cov(X) \succeq 0$ with $\Var(X_i) = p_i(1-p_i)$; hence whenever its off-diagonal covariances are all nonnegative, $\Cov(X) \in \Fdnn(p)$ already holds. Furthermore, because any symmetric matrix with nonnegative off-diagonal entries admits a diagonally dominant PSD completion (by setting each diagonal entry equal to its row sum), the cap-free cone violation $t^*(\infty)$ over $\Kdnn$ equals the entrywise nonnegative-orthant violation $Z_{\mathrm{orth}}$ \emph{identically by definition}. Consequently, observing $t^*(\mathbf{u}(\alpha)) = t^*(\frac{1}{4}) = t^*(\infty) = Z_{\mathrm{orth}}$ does not provide independent statistical corroboration across separate cones; rather, it verifies strictly that the empirical diagonal variance caps $\mathbf{u}(\alpha)$ and $\frac{1}{4}$ are non-binding. Conversely, a rejection of $\Fdnn(\mathbf{u}(\alpha))$ driven by \emph{positive} off-diagonal covariances that vanishes under $\Kdnn$ (or $u_i = \frac{1}{4}$) cannot be explained by a common-support binary conformational mixture alone and instead acts as a sharp \emph{model-specification diagnostic} (for example, flagging background-inversion or pre-RT coupling mismatch at near-zero-reactivity sites). We audit whether diagonal caps bind explicitly across every live dataset in Sections~\ref{sec:exp_add} and~\ref{sec:exp_viral}.
\end{remark}

\begin{theorem}[All-Order Exact Multiplicative-Masking Background Inversion and Pre-RT Coupling Bound]
\label{thm:1c}
Let $Y_i = \max(X_i^{\mathrm{chem}}, E_i)$, where $E \in \{0,1\}^L$ is an arbitrary (possibly negatively or higher-order correlated) background error process observed in an untreated control library.
\begin{enumerate}
\item \emph{Exact all-order survival-ratio inversion (post-RT background $X^{\mathrm{chem}} \perp\!\!\!\perp E$ conditional on read survival):} For every subset $S \subseteq \{1,\dots,L\}$ with $P_{0\cdots 0}^{\mathrm{untr}}(S) > 0$,
\begin{equation}
  M_S^{\mathrm{chem}} := \E\!\left[\prod_{i\in S}(1-X_i^{\mathrm{chem}}) \,\Big|\, \Surv = 1\right]
  = \frac{P_{0\cdots 0}^{\mathrm{obs}}(S)}{P_{0\cdots 0}^{\mathrm{untr}}(S)}.
  \label{eq:thm1c_allorder}
\end{equation}
Denoting $\bar{r}_i := M_{\{i\}}^{\mathrm{chem}} = (1-p_i^{\mathrm{obs}})/(1-e_i)$, the exact population 1st-, 2nd-, and 3rd-order chemical central cumulants conditional on $\Surv = 1$ for pairwise distinct $(i,j,k)$ are
\begin{align}
  p_i^{\mathrm{chem}} &= 1 - \bar{r}_i, \nonumber\\
  C_{ij}^{\mathrm{chem}} &= M_{\{i,j\}}^{\mathrm{chem}} - \bar{r}_i\bar{r}_j
  = \frac{C_{ij}^{\mathrm{obs}} - \bar{r}_i\bar{r}_j\, C_{ij}^{\mathrm{untr}}}{P_{00}^{\mathrm{untr}}(i,j)},
  \label{eq:thm1c_2nd}\\
  T_{ijk}^{\mathrm{chem}} &= -M_{\{i,j,k\}}^{\mathrm{chem}}
  + \bar{r}_i M_{\{j,k\}}^{\mathrm{chem}} + \bar{r}_j M_{\{i,k\}}^{\mathrm{chem}} + \bar{r}_k M_{\{i,j\}}^{\mathrm{chem}}
  - 2\,\bar{r}_i\bar{r}_j\bar{r}_k.
  \label{eq:thm1c_3rd}
\end{align}
Whenever no chemical modification occurs ($Y \stackrel{d}{=} E$), $M_S^{\mathrm{chem}} \equiv 1$ for all $S$, forcing $p_i^{\mathrm{chem}} = C_{ij}^{\mathrm{chem}} = T_{ijk}^{\mathrm{chem}} = 0$ identically regardless of arbitrary correlations in $E$. In finite-sample plug-in estimation, all singleton, pair, and triple survival counts for a given target must be computed on the identical complete-coverage read subset, flagging unidentified denominators ($P_{0\cdots 0}^{\mathrm{untr}} < 10^{-4}$) rather than flooring them.
\item \emph{Pre-RT lesion coupling bound:} Suppose $E$ instead represents pre-RT lesions that trigger multiplicative RT dropoff, with read-survival probability $\Prob(\Surv=1 \mid Y) = \prod_{\ell=1}^L q_\ell^{Y_\ell}$ in treated reads and $\Prob(\Surv=1 \mid E) = \prod_{\ell=1}^L q_\ell^{E_\ell}$ in untreated reads (with $X^{\mathrm{chem}} \perp\!\!\!\perp E$ before RT). Let $\tilde{\Prob}_{\mathrm{ind}} := \Prob_{X^{\mathrm{chem}}\mid \Surv(X^{\mathrm{chem}})=1}\otimes \Prob_{E\mid \Surv(E)=1}$, $\Psi(X^{\mathrm{chem}}, E) := \prod_{\ell=1}^L q_\ell^{-X_\ell^{\mathrm{chem}} E_\ell} \ge 1$, and $\dTV := \dTV(\Prob_{\mathrm{pre\text{-}RT}}, \tilde{\Prob}_{\mathrm{ind}})$. Then: (a) if $E_1,\dots,E_L$ are independent across sites, $\mathcal{H}_0$ still satisfies Theorem~\ref{thm:1a} identically on observed $Y$; and (b) for arbitrarily correlated pre-RT errors,
\begin{equation}
  \dTV
  \;\le\; 1 - \frac{1}{\E_{\mathrm{ind}}[\Psi]}
  \;\le\; \E_{\mathrm{ind}}\!\left[\prod_{\ell=1}^L\left(1 + \frac{1-q_\ell}{q_\ell}X_\ell^{\mathrm{chem}} E_\ell\right) - 1\right],
  \label{eq:pre_rt_bound}
\end{equation}
whose first-order sparse expansion is $\sum_{\ell=1}^L \frac{1-q_\ell}{q_\ell}\tilde{p}_\ell^{\mathrm{chem}}\tilde{e}_\ell$ (with the exact overlap product in \eqref{eq:pre_rt_bound} serving as the uniform upper bound). Propagating $\dTV$ through all denominators gives, for every pair $(i,j)$ with $P_{00}^{\mathrm{untr}}(i,j) > 0$,
\begin{align}
  \big|C_{ij}^{\mathrm{chem,pre\text{-}RT}} - C_{ij}^{\mathrm{chem,true}}\big|
  &\le \dTV\!\left(\frac{1}{P_{00}^{\mathrm{untr}}(i,j)} + \frac{1}{P_0^{\mathrm{untr}}(i)} + \frac{1}{P_0^{\mathrm{untr}}(j)}\right) + \frac{\dTV^2}{P_0^{\mathrm{untr}}(i)\,P_0^{\mathrm{untr}}(j)} \nonumber\\
  &\le \frac{3\,\dTV}{P_{00}^{\mathrm{untr}}(i,j)} + \frac{\dTV^2}{P_0^{\mathrm{untr}}(i)\,P_0^{\mathrm{untr}}(j)}.
  \label{eq:pre_rt_cov_unclip}
\end{align}
Moreover, clipping each singleton survival ratio to $[0,1]$ via $\bar{r}_i^{\mathrm{clip}} := \operatorname{clip}(P_0^{\mathrm{obs}}(i)/P_0^{\mathrm{untr}}(i),\, 0,\, 1)$ eliminates the quadratic term identically:
\begin{equation}
  \big|C_{ij}^{\mathrm{chem,pre\text{-}RT,clip}} - C_{ij}^{\mathrm{chem,true}}\big|
  \;\le\; \dTV\!\left(\frac{1}{P_{00}^{\mathrm{untr}}(i,j)} + \frac{1}{P_0^{\mathrm{untr}}(i)} + \frac{1}{P_0^{\mathrm{untr}}(j)}\right)
  \;\le\; \frac{3\,\dTV}{P_{00}^{\mathrm{untr}}(i,j)}.
  \label{eq:pre_rt_cov_clip}
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
For Part~1, \eqref{eq:masking} gives $\prod_{i\in S} U_i = (\prod_{i\in S} R_i)(\prod_{i\in S} V_i)$, so conditional independence $R \perp\!\!\!\perp V$ given $\Surv=1$ yields \eqref{eq:thm1c_allorder}. Because $X_i^{\mathrm{chem}} - p_i^{\mathrm{chem}} = -(R_i - \bar{r}_i)$, expanding $(-1)^2\E[(R_i-\bar{r}_i)(R_j-\bar{r}_j) \mid \Surv=1]$ and $(-1)^3\E[(R_i-\bar{r}_i)(R_j-\bar{r}_j)(R_k-\bar{r}_k) \mid \Surv=1]$ yields \eqref{eq:thm1c_2nd}--\eqref{eq:thm1c_3rd}. For Part~2, if $E_\ell$ are independent across $\ell$, the combined per-base reactivity $1-(1-e_i)e^{-k_i d}$ remains non-decreasing in $d$, preserving Theorem~\ref{thm:1a} exactly. For correlated pre-RT errors, using $\max(a,b) = a+b-ab$ for $a,b\in\{0,1\}$ gives $\Prob(\Surv=1 \mid Y) = \Prob(\Surv=1 \mid X^{\mathrm{chem}})\Prob(\Surv=1 \mid E)\Psi$, so $d\Prob_{\mathrm{pre\text{-}RT}}/d\tilde{\Prob}_{\mathrm{ind}} = \Psi/\bar{\Psi}$ with $\bar{\Psi} := \E_{\mathrm{ind}}[\Psi] \ge 1$. Because $\Psi \ge 1$, $\dTV = \E_{\mathrm{ind}}[(1-\Psi/\bar{\Psi})_+] \le 1 - 1/\bar{\Psi} \le \bar{\Psi}-1$, proving \eqref{eq:pre_rt_bound}. Next, set $A := P_{00}^{\mathrm{obs,pre}}(i,j)$, $A_0 := P_{00}^{\mathrm{obs,ind}}(i,j)$, $B_i := P_0^{\mathrm{obs,pre}}(i)$, and $B_{i,0} := \bar{r}_i^{\mathrm{true}} P_0^{\mathrm{untr}}(i)$ with $\bar{r}_i^{\mathrm{true}} \in [0,1]$. Because $\{U_i=U_j=1\}$ and $\{U_i=1\}$ are single events, $|A - A_0| \le \dTV$ and $|B_i - B_{i,0}| \le \dTV$. Expanding $B_i B_j - B_{i,0}B_{j,0} = (B_i-B_{i,0})B_{j,0} + B_{i,0}(B_j-B_{j,0}) + (B_i-B_{i,0})(B_j-B_{j,0})$, dividing by $P_0^{\mathrm{untr}}(i)P_0^{\mathrm{untr}}(j)$, and using $B_{i,0}/P_0^{\mathrm{untr}}(i) = \bar{r}_i^{\mathrm{true}} \in [0,1]$ alongside $P_{00}^{\mathrm{untr}}(i,j) \le \min(P_0^{\mathrm{untr}}(i), P_0^{\mathrm{untr}}(j))$ gives \eqref{eq:pre_rt_cov_unclip}. Finally, since $\operatorname{clip}(\cdot,0,1)$ is $1$-Lipschitz and fixes $\bar{r}_i^{\mathrm{true}} \in [0,1]$, $|\bar{r}_i^{\mathrm{clip}} - \bar{r}_i^{\mathrm{true}}| \le \dTV / P_0^{\mathrm{untr}}(i)$ and $|\bar{r}_i^{\mathrm{clip}}\bar{r}_j^{\mathrm{clip}} - \bar{r}_i^{\mathrm{true}}\bar{r}_j^{\mathrm{true}}| \le |\bar{r}_i^{\mathrm{clip}}-\bar{r}_i^{\mathrm{true}}| + |\bar{r}_j^{\mathrm{clip}}-\bar{r}_j^{\mathrm{true}}|$, yielding \eqref{eq:pre_rt_cov_clip}.
\end{proof}

\begin{theorem}[Archival Left-Truncation Bias and Exact Leave-Two-Out (L2O) Debiasing]
\label{thm:1d}
Suppose an archival single-molecule mutation map (such as public DRACO \texttt{.mm} archives~\cite{morandi2021genome,borovska2026identification} with $m_0 = 2$) retains strictly reads with total mutation count $M_{\mathrm{all}} := \sum_{\ell=1}^{L} X_\ell \ge m_0$ across $L$ monitored sites. Define the leave-two-out count $M_{-ij} := M_{\mathrm{all}} - X_i - X_j = \sum_{\ell \notin \{i,j\}} X_\ell$ and the Leave-Two-Out (L2O) conditional covariance $C_{ij}^{\mathrm{L2O}} := \Cov(X_i, X_j \mid M_{-ij} \ge m_0, \Surv=1)$. Then:
\begin{enumerate}
\item \emph{Exact negative bias under fixed-dose left-truncation ($m_0 = 2$, $L \ge 3$):} For any single rigid RNA at fixed dose ($X_\ell \sim \operatorname{Bern}(p_\ell)$ independent, at least two $p_\ell > 0$, $\lambda := \sum_\ell p_\ell$),
\[
  \Cov(X_i, X_j \mid M_{\mathrm{all}} \ge 2)
  = \frac{p_i p_j}{\Prob(M_{\mathrm{all}} \ge 2)^2}\,\Big[\Prob(M_{\mathrm{all}} \ge 2) - \Prob(M_{-i} \ge 1)\Prob(M_{-j} \ge 1)\Big].
\]
Writing $q_0 := \prod_{\ell\notin\{i,j\}}(1-p_\ell)$ and $q_1 := \sum_{\ell\notin\{i,j\}} p_\ell \prod_{m\notin\{i,j,\ell\}}(1-p_m)$, the bracket equals $(1-p_i)(1-p_j)[q_0(1-q_0)-q_1]$ identically, which is \emph{strictly negative} for every fixed-dose rigid RNA with $L \ge 3$ interior sites $p_\ell \in (0,1)$. In the Poisson limit ($\max_\ell p_\ell \to 0$ with total rate $\lambda := \sum_\ell p_\ell > 0$ fixed),
\[
  \frac{\Cov(X_i, X_j \mid M_{\mathrm{all}} \ge 2)}{p_i p_j}
  \;\longrightarrow\; \frac{e^{-\lambda}(1 - \lambda - e^{-\lambda})}{\big(1 - (1+\lambda)e^{-\lambda}\big)^2} < 0,
\]
and in the further diffuse small-total-rate limit ($\lambda \to 0$ with $\max_\ell p_\ell / \lambda \to 0$, which excludes fixed-$L$ cases such as $L=3$ equal-$p$ where the limit is $-1/9$ rather than $-2/9$), $\Cov(X_i, X_j \mid M_{\mathrm{all}} \ge 2) \sim -2p_i p_j/\lambda^2 < 0$. Two exact boundary caveats apply: (i) when $L = 2$ (only two reactive sites), $M_{\mathrm{all}} \ge 2$ forces $X_1 = X_2 = 1$ with covariance $0$; and (ii) under strongly heterogeneous cell-to-cell dose $\nu(d)$, positive dose-induced covariance can partially offset or reverse the fixed-dose negative left-truncation bias.
\item \emph{Exact observability from pre-filtered archives:} Whenever $M_{-ij} \ge m_0$, automatically $M_{\mathrm{all}} = M_{-ij} + X_i + X_j \ge m_0$ for all $(X_i, X_j)\in\{0,1\}^2$. Hence $\{M_{-ij} \ge m_0\}$ is $100\%$ observable inside the left-truncated archive without reprocessing raw BAMs; for $m_0 = 2$,
\[
  \{M_{-ij} \ge 2\} = \{M_{\mathrm{all}} \ge 4\} \sqcup \{M_{\mathrm{all}} = 3,\; X_i+X_j \le 1\} \sqcup \{M_{\mathrm{all}} = 2,\; X_i=X_j=0\}.
\]
\item \emph{Exact dose- and RT-dropoff-immune entrywise FKG nonnegativity:} Under $\mathcal{H}_0$ with arbitrary $\nu(d)$ and multiplicative RT survival $q_\ell \in (0,1]$: (a) for background-free chemical indicators ($X = X^{\mathrm{chem}}$, $E \equiv 0$, $\Prob(\Surv=1 \mid X^{\mathrm{chem}}) = \prod_\ell q_\ell^{X_\ell^{\mathrm{chem}}}$) with leave-two-out count $M_{-ij}^{\mathrm{chem}} := \sum_{\ell\notin\{i,j\}} X_\ell^{\mathrm{chem}}$, for every pair $i \neq j$ with $\Prob(M_{-ij}^{\mathrm{chem}} \ge m_0 \mid \Surv=1) > 0$,
\begin{equation}
  C_{ij}^{\mathrm{L2O}} := \Cov(X_i^{\mathrm{chem}}, X_j^{\mathrm{chem}} \mid M_{-ij}^{\mathrm{chem}} \ge m_0, \Surv=1) = \Cov_{\tilde{\nu}_{ij}}\!\big(\tilde{r}_i(D), \tilde{r}_j(D)\big) \;\ge\; 0,
  \label{eq:l2o}
\end{equation}
where $d\tilde{\nu}_{ij}(d) \propto \Prob(M_{-ij}^{\mathrm{chem}} \ge m_0 \mid D=d, \Surv=1)\,d\tilde{\nu}(d)$ is a valid probability measure on $[0,\infty)$; (b) for observed indicators $Y_\ell = \max(X_\ell^{\mathrm{chem}}, E_\ell)$ with leave-two-out count $M_{-ij}^{\mathrm{obs}} := \sum_{\ell\notin\{i,j\}} Y_\ell$, if the background vector $E = (E_1,\dots,E_L)$ has mutually independent coordinates across sites \emph{and} is independent of $(D, X^{\mathrm{chem}})$---either pre-RT with $\Prob(\Surv=1 \mid Y) = \prod_\ell q_\ell^{Y_\ell}$, or post-RT with $E \perp\!\!\!\perp (D, X^{\mathrm{chem}}, \Surv)$ and $\Prob(\Surv=1 \mid X^{\mathrm{chem}}) = \prod_\ell q_\ell^{X_\ell^{\mathrm{chem}}}$---then the surviving observed coordinates remain conditionally independent given $(D=d, \Surv=1)$ with monotone non-decreasing effective observed response $\tilde{r}_\ell^{\mathrm{obs}}(d) \in [0,1]$, yielding identically
\[
  C_{ij}^{\mathrm{L2O,obs}} := \Cov(Y_i, Y_j \mid M_{-ij}^{\mathrm{obs}} \ge m_0, \Surv=1) = \Cov_{\tilde{\nu}_{ij}^{\mathrm{obs}}}\!\big(\tilde{r}_i^{\mathrm{obs}}(D), \tilde{r}_j^{\mathrm{obs}}(D)\big) \;\ge\; 0
\]
whenever $\Prob(M_{-ij}^{\mathrm{obs}} \ge m_0 \mid \Surv=1) > 0$, where $d\tilde{\nu}_{ij}^{\mathrm{obs}}(d) \propto \Prob(M_{-ij}^{\mathrm{obs}} \ge m_0 \mid D=d, \Surv=1)\,d\tilde{\nu}^{\mathrm{obs}}(d)$ (with $d\tilde{\nu}^{\mathrm{obs}}$ the corresponding survival-tilted dose law). Note that coordinate independence among $E_\ell$ alone does \emph{not} suffice without $E \perp\!\!\!\perp (D, X^{\mathrm{chem}})$. Furthermore, any upper mutation-count cap applied alongside left-truncation must also be strictly leave-two-out ($m_0 \le M_{-ij} \le M_{\max}-2$, or omitted altogether) to preserve conditional independence of the focal pair from the conditioning event given $(D=d, \Surv=1)$: an inclusive upper cap $M_{\mathrm{all}} \le M_{\max}$ re-couples $(X_i, X_j)$, breaking the FKG nonnegativity guarantee (inducing strictly negative covariance at fixed dose whenever $m_0 + 1 \le M_{\max} < L$ with $0 \le m_0 \le L - 2$ and $p_\ell \in (0,1)$, whereas at the degenerate boundary $M_{\max} = m_0$ both focal indicators are forced to $0$ with covariance identically $0$, and under strong positive dose dispersion an inclusive cap can still produce positive covariance).
\end{enumerate}
\end{theorem}

\begin{proof}
For Part~1, $\Prob(X_i=X_j=1 \mid M_{\mathrm{all}} \ge 2) = p_i p_j / \Prob(M_{\mathrm{all}}\ge 2)$ and $\Prob(X_i=1 \mid M_{\mathrm{all}}\ge 2) = p_i\Prob(M_{-i}\ge 1)/\Prob(M_{\mathrm{all}}\ge 2)$. Expanding in terms of $M_{-ij}$ gives $\Prob(M_{-i}\ge 1) = 1 - (1-p_j)q_0$, $\Prob(M_{-j}\ge 1) = 1 - (1-p_i)q_0$, and $\Prob(M_{\mathrm{all}}\ge 2) = 1 - (1-p_i)(1-p_j)(q_0+q_1) - (p_i(1-p_j)+p_j(1-p_i))q_0$. Subtracting $\Prob(M_{-i}\ge 1)\Prob(M_{-j}\ge 1)$ cancels all lower-order terms identically, leaving $(1-p_i)(1-p_j)[q_0(1-q_0)-q_1]$. When $L \ge 3$ and $p_\ell \in (0,1)$, Bernoulli/Weierstrass's inequality gives $1 - q_0 = 1 - \prod_{\ell\notin\{i,j\}}(1-p_\ell) \le \sum_{\ell\notin\{i,j\}} p_\ell < \sum_{\ell\notin\{i,j\}} \frac{p_\ell}{1-p_\ell} = q_1/q_0$, proving strict negativity for every finite $L \ge 3$. Taking $\max_\ell p_\ell \to 0$ at fixed $\lambda > 0$ (so $\sum_{\ell\notin\{i,j\}} p_\ell = \lambda - p_i - p_j \to \lambda$) gives $q_0 \to e^{-\lambda}$, $q_1 \to \lambda e^{-\lambda}$, and $\Prob(M_{\mathrm{all}}\ge 2) \to 1 - (1+\lambda)e^{-\lambda}$, yielding the exact Poisson limit $p_i p_j e^{-\lambda}(1-\lambda-e^{-\lambda})/(1-(1+\lambda)e^{-\lambda})^2$; for $\lambda \to 0$ with $\max_\ell p_\ell/\lambda \to 0$ we expand directly, with errors uniform in $L$: $q_0(1-q_0)-q_1 = -\frac{1}{2}(s_1^2+s_2) + O(\lambda^3)$ and $\Prob(M_{\mathrm{all}}\ge 2) = \frac{1}{2}\big(\lambda^2 - \sum_\ell p_\ell^2\big) + O(\lambda^3)$, where $s_1 := \sum_{\ell\notin\{i,j\}} p_\ell = \lambda(1+o(1))$ and $s_2 := \sum_{\ell\notin\{i,j\}} p_\ell^2 \le \lambda\max_\ell p_\ell = o(\lambda^2)$, giving $-2p_i p_j/\lambda^2$. Part~2 is immediate because $X_i, X_j \ge 0$. For Part~3(a), by Theorem~\ref{thm:1a}, $(X_i^{\mathrm{chem}}, X_j^{\mathrm{chem}})$ is conditionally independent of $M_{-ij}^{\mathrm{chem}}$ given $(D=d, \Surv=1)$ with monotone non-decreasing $\tilde{r}_\ell(d)$; conditioning on $\{M_{-ij}^{\mathrm{chem}} \ge m_0\}$ (or $\{m_0 \le M_{-ij}^{\mathrm{chem}} \le M_{\max}-2\}$) leaves the conditional law of $(X_i^{\mathrm{chem}}, X_j^{\mathrm{chem}}) \mid (D=d, \Surv=1)$ unchanged while reweighting the 1D dose density to $d\tilde{\nu}_{ij}(d)$, so Chebyshev/FKG monotonicity yields \eqref{eq:l2o}. For Part~3(b), when $E$ has mutually independent coordinates with $e_\ell := \Prob(E_\ell = 1)$ and $E \perp\!\!\!\perp (D, X^{\mathrm{chem}})$: (i) in the pre-RT regime with $\Prob(\Surv=1\mid Y)=\prod_\ell q_\ell^{Y_\ell}$, conditional on $D=d$ the variables $Y_\ell = \max(X_\ell^{\mathrm{chem}}, E_\ell)$ are mutually independent with $r_\ell^{\mathrm{obs}}(d) := 1-(1-e_\ell)e^{-k_\ell d}$ non-decreasing in $d$, and Bayes conditioning on $\prod_\ell q_\ell^{Y_\ell}$ factors identically across sites as in Theorem~\ref{thm:1a} to give conditionally independent $Y_\ell \mid (D=d,\Surv=1) \sim \operatorname{Bern}(\tilde{r}_\ell^{\mathrm{obs}}(d))$ with $\tilde{r}_\ell^{\mathrm{obs}}(d) := q_\ell r_\ell^{\mathrm{obs}}(d)/[1-(1-q_\ell)r_\ell^{\mathrm{obs}}(d)]$ non-decreasing in $d$ and valid tilted dose law $d\tilde{\nu}^{\mathrm{obs}}(d) \propto \prod_\ell [1-(1-q_\ell)r_\ell^{\mathrm{obs}}(d)]\,d\nu(d)$; (ii) in the post-RT regime with $E \perp\!\!\!\perp (D, X^{\mathrm{chem}}, \Surv)$ and $\Prob(\Surv=1\mid X^{\mathrm{chem}})=\prod_\ell q_\ell^{X_\ell^{\mathrm{chem}}}$, Theorem~\ref{thm:1a} gives conditionally independent $X_\ell^{\mathrm{chem}} \mid (D=d,\Surv=1) \sim \operatorname{Bern}(\tilde{r}_\ell(d))$ under $d\tilde{\nu}^{\mathrm{obs}} := d\tilde{\nu}$, and combining with independent $E_\ell$ yields conditionally independent $Y_\ell \mid (D=d,\Surv=1) \sim \operatorname{Bern}(\tilde{r}_\ell^{\mathrm{obs}}(d))$ with $\tilde{r}_\ell^{\mathrm{obs}}(d) := e_\ell + (1-e_\ell)\tilde{r}_\ell(d)$ non-decreasing in $d$. In both regimes, $(Y_i, Y_j)$ is conditionally independent of $M_{-ij}^{\mathrm{obs}}$ given $(D=d,\Surv=1)$, so Chebyshev/FKG monotonicity gives $C_{ij}^{\mathrm{L2O,obs}} \ge 0$. By contrast, at fixed dose with $p_\ell \in (0,1)$ and $0 \le m_0 \le L - 2$, let $E := \{M_{-ij} \ge m_0,\; M_{\mathrm{all}} \le M_{\max}\}$ and $A_k := \Prob(m_0 \le M_{-ij} \le M_{\max}-k)$ ($k\in\{0,1,2\}$). By conditional independence of $X_i, X_j, M_{-ij}$, $\Prob(E)^2 \Cov(X_i, X_j \mid E) = p_i(1-p_i)p_j(1-p_j)(A_2 A_0 - A_1^2)$. At the degenerate boundary $M_{\max} = m_0$, $A_2 = A_1 = 0$ forces $X_i = X_j = 0$ on $E$, so $\Cov(X_i, X_j \mid E) = 0$. Whenever $m_0 + 1 \le M_{\max} < L$, set $t := M_{\max}-1 \in \{m_0, \dots, L-2\}$ and $f(r) := \Prob(M_{-ij} = r)$ (strictly positive on $\{0,\dots,L-2\}$ and strictly log-concave as a Poisson-binomial mass function, with $f(L-1) := 0$). Writing $A_0 = A_1 + f(t+1)$ and $A_2 = A_1 - f(t)$ yields $A_2 A_0 - A_1^2 = A_2 f(t+1) - A_1 f(t) = \sum_{s=m_0}^{t-1}[f(s)f(t+1) - f(s+1)f(t)] - f(m_0)f(t) < 0$ strictly (every summand is strictly negative by strict log-concavity when $t \le L-3$ and equals $-f(s+1)f(t)<0$ when $t=L-2$, while $-f(m_0)f(t)<0$ always), proving $\Cov(X_i, X_j \mid E) < 0$.
\end{proof}

\begin{remark}[Exact Orthant Diagnostics vs.\ Matrix PSD and Archival Background Scope Under L2O]
\label{rem:l2o_scope}
Because $\tilde{\nu}_{ij}$ depends on the excluded pair $(i,j)$ (and under heavy-tailed rare high-dose mixtures, the pair-to-pair measure shift need not vanish even when all marginal reactivities approach zero), \emph{entrywise} nonnegativity $C_{ij}^{\mathrm{L2O}} \ge 0$ in \eqref{eq:l2o} is exact, whereas assembling $C_{ij}^{\mathrm{L2O}}$ across distinct pairs into a single global PSD matrix is not guaranteed without explicit selection-probability control. Furthermore, public DRACO \texttt{.mm} archives lack paired untreated control libraries and (in Borovsk\'a et al.~\cite{borovska2026identification}) are pre-filtered upstream by a $10\%$ read-level edit-rate upper cutoff in addition to $m \ge 2$: applying lower-only L2O directly to observed calls $Y$ requires both coordinate-independent background $E$ independent of $(D, X^{\mathrm{chem}})$ (under the pre-RT or post-RT survival assumptions of Theorem~\ref{thm:1d} Part~3(b)) and no active inclusive upper cap (correlated or chemically coupled background errors, or an active inclusive $10\%$ read-level upper cap per Theorem~\ref{thm:1d} Part~3, can still induce negative covariance under $\mathcal{H}_0$). Accordingly, all live archival DRACO L2O analyses in Section~\ref{sec:exp_draco} operate strictly on the entrywise nonnegative-orthant cone with matched one-sided paired multinomial block-ratio bootstrap nominal tail scores and are interpreted strictly as lower-truncation-adjusted heterogeneity contrasts within a $10\%$-edit-rate pre-filtered archival population rather than certified null rejections.
\end{remark}

\subsection{Pillar II: Laplace-Frailty Survival-Function Obstruction for Localized Unfolding}

Pillar~I flags mutually exclusive base-pair switching ($C_{ij}^{\mathrm{chem}} < 0$) with zero kinetic assumptions, but a localized domain that unfolds comonotonically while a second domain remains static produces nonnegative covariances ($Z_{\mathrm{orth}} = 0$). Pillar~II breaks this degeneracy via the classical Laplace-frailty survival representation~\cite{marshall1988families,mcneil2009multivariate}.

\begin{theorem}[Kinetic-Dose Laplace-Frailty Survival-Function Obstruction]
\label{thm:2}
Under $\mathcal{H}_0$ at $q_i = 1$, let $\mathcal{L}_\nu(s) := \int_0^\infty e^{-sd}\,d\nu(d)$ be the Laplace transform of an arbitrary 1D dose measure $\nu$ on $[0,\infty)$ with zero-dose atom $a := \nu(\{0\}) \in [0,1)$. (In the degenerate case $a = 1$, i.e., $\nu = \delta_0$, $M_S^{\mathrm{chem}} \equiv 1$ identically for all $S$.) When $a < 1$, $\mathcal{L}_\nu : [0,\infty) \to (a, 1]$ is strictly decreasing with strictly decreasing inverse $\psi := \mathcal{L}_\nu^{-1} : (a, 1] \to [0,\infty)$ on its range, and:
\begin{enumerate}
\item For every subset $S \subseteq \{1,\dots,L\}$, the joint zero-mutation survival probabilities obey the exact Laplace-frailty survival identity $M_S^{\mathrm{chem}} = \mathcal{L}_\nu\!\big(\sum_{i\in S} k_i\big) = \mathcal{L}_\nu\!\big(\sum_{i\in S}\psi(M_i^{\mathrm{chem}})\big)$ on $(a,1]^{|S|}$.
\item \emph{Zero-parameter isoreactivity monotonicity and localized-unfolding separation:} For any two pairs $(i_1,i_2), (j_1,j_2) \in \Pdelta$,
\[
  M_{i_1}^{\mathrm{chem}} \le M_{j_1}^{\mathrm{chem}} \;\;\text{and}\;\; M_{i_2}^{\mathrm{chem}} \le M_{j_2}^{\mathrm{chem}}
  \quad\Longrightarrow\quad
  M_{i_1 i_2}^{\mathrm{chem}} \le M_{j_1 j_2}^{\mathrm{chem}}.
\]
Moreover, if $M_{j_1 j_2}^{\mathrm{chem}} = M_{j_1}^{\mathrm{chem}} M_{j_2}^{\mathrm{chem}}$ for even one reactive pair ($M_{j_1}^{\mathrm{chem}}, M_{j_2}^{\mathrm{chem}} < 1$), then $\nu$ is a point mass and $C_{i_1 i_2}^{\mathrm{chem}} = 0$ for every pair. Thus localized domain unfolding (positive covariance in Domain~A, zero covariance of a reactive pair in static Domain~B) exits the Laplace-frailty survival family $\Kdose$ of all set functions $S \mapsto \mathcal{L}_\nu\big(\sum_{i\in S} k_i\big)$.
\item \emph{Explicit finite-RT-dropoff and bounded-support grid-discretization envelopes:} For $q_i \in (0,1]$, $1 - \tilde{r}_i(d) = e^{-k_i d}/[1-(1-q_i)(1-e^{-k_i d})]$ satisfies $0 \le \frac{1-\tilde{r}_i(d)}{e^{-k_i d}} - 1 \le \frac{(1-q_i)r_i(d)}{q_i}$. Furthermore, when $\nu$ has bounded support on $[0, d_{\max}]$ approximated on a uniform grid of spacing $\Delta d$ that starts at $0$ and whose last node is at least $d_{\max} - \Delta d/2$, $|\mathcal{L}_\nu(k) - \mathcal{L}_{\nu_{\mathrm{grid}}}(k)| \le \frac{1}{2}k\,\Delta d$ (and symmetrically, approximating a bounded-rate mixture $k \in [k_{\min}, k_{\max}]$ on a uniform grid of spacing $\Delta k$ that starts at $k_{\min}$ and whose last node is at least $k_{\max} - \Delta k/2$, at nominal dose $d \le d_{\max}$ incurs discretization error at most $\frac{1}{2}d_{\max}\Delta k$).
\end{enumerate}
\end{theorem}

\begin{proof}
When $a = \nu(\{0\}) < 1$, $\nu((0,\infty)) = 1 - a > 0$. For any $0 \le s_1 < s_2$, $e^{-s_2 d} < e^{-s_1 d}$ pointwise for every $d > 0$ (and equals $1$ at $d=0$), so $\mathcal{L}_\nu(s_2) - \mathcal{L}_\nu(s_1) = \int_{(0,\infty)} (e^{-s_2 d} - e^{-s_1 d})\,d\nu(d) < 0$ directly without requiring $\E[D] < \infty$. Since $\mathcal{L}_\nu(0) = 1$, $\mathcal{L}_\nu$ is continuous on $[0,\infty)$ by dominated convergence, and $\lim_{s\to\infty}\mathcal{L}_\nu(s) = a$, its inverse $\psi = \mathcal{L}_\nu^{-1} : (a,1]\to[0,\infty)$ is strictly decreasing. At $q_i = 1$, $M_S^{\mathrm{chem}} = \E_\nu[\prod_{i\in S} e^{-k_i D}] = \mathcal{L}_\nu(\sum_{i\in S} k_i)$ and $k_i = \psi(M_i^{\mathrm{chem}})$. Since both $\mathcal{L}_\nu$ and $\psi$ are strictly decreasing, $(u,v)\mapsto \mathcal{L}_\nu(\psi(u)+\psi(v))$ is strictly increasing in both arguments. If $\mathcal{L}_\nu(k_{j_1}+k_{j_2}) = \mathcal{L}_\nu(k_{j_1})\mathcal{L}_\nu(k_{j_2})$ with $k_{j_1}, k_{j_2} > 0$, then $\Cov_\nu(e^{-k_{j_1}D}, e^{-k_{j_2}D}) = 0$; strict monotonicity of $e^{-kd}$ forces $D$ to be $\nu$-a.s.\ constant, giving $C_{i_1 i_2}^{\mathrm{chem}} = 0$ identically. The $(1-q_i)$ bound follows from $1-(1-q_i)r_i \in [q_i,1]$, and the grid discretization envelope follows from $|e^{-kd}-e^{-kd'}| \le k|d-d'| \le \frac{1}{2}k\,\Delta d$ when mapping each point $d \in [0, d_{\max}]$ to its nearest grid node.
\end{proof}

\subsection{Pillar III: Reactivity-Blindness Twins and Scale-Free Triple-Cumulant Free Energy}

\begin{theorem}[Pairwise Reactivity-Blindness Twins]
\label{thm:3a}
Consider a homogeneous-dose two-state RNA switch with RT-surviving state fractions $(w, 1-w)$ ($w\in(0,1)$), whose surviving chemical indicators $X_1^{\mathrm{chem}},\dots,X_L^{\mathrm{chem}}$ are mutually independent conditional on conformational state $Z\in\{0,1\}$ and read survival $\Surv = 1$, with true per-base reactivity vectors $(\mathbf{p}^{(1)}, \mathbf{p}^{(2)}) \in (0,1)^L$, mean $\bar{\mathbf{p}} = w\mathbf{p}^{(1)} + (1-w)\mathbf{p}^{(2)}$, and contrast $\boldsymbol{\Delta} := \mathbf{p}^{(1)} - \mathbf{p}^{(2)}$. Then $\bar{\mathbf{p}}$ and the entire off-diagonal covariance matrix $C_{ij}^{\mathrm{chem}} = w(1-w)\Delta_i\Delta_j$ ($i\neq j$) are identically invariant under the continuous one-parameter gauge family
\[
  w \mapsto w', \qquad
  \boldsymbol{\Delta}' := \pm\sqrt{\frac{w(1-w)}{w'(1-w')}}\,\boldsymbol{\Delta}, \qquad
  \mathbf{p}'^{(1)} := \bar{\mathbf{p}} + (1-w')\boldsymbol{\Delta}', \qquad
  \mathbf{p}'^{(2)} := \bar{\mathbf{p}} - w'\boldsymbol{\Delta}',
\]
for every $w'$ that keeps $\mathbf{p}'^{(1)}, \mathbf{p}'^{(2)}$ in $[0,1]^L$. If $\boldsymbol{\Delta} \neq \mathbf{0}$, these $w'$ form a closed interval $[w_{\min}, w_{\max}]$ with $w$ in its interior for the sign $+$, and the reflected interval $[1-w_{\max}, 1-w_{\min}]$ for the sign $-$, which contains the label swap $w' = 1-w$, $\boldsymbol{\Delta}' = -\boldsymbol{\Delta}$. If $\boldsymbol{\Delta} = \mathbf{0}$, every $w' \in (0,1)$ is allowed. Thus pairwise co-mutation matrices alone can never identify $w$ or the survivor log-odds $\ln(w/(1-w))$ (or equilibrium $\Delta G$) without external reactivity calibration.
\end{theorem}

\begin{proof}
Direct substitution gives $w'\mathbf{p}'^{(1)} + (1-w')\mathbf{p}'^{(2)} = \bar{\mathbf{p}}$ and $w'(1-w')\Delta'_i\Delta'_j = w(1-w)\Delta_i\Delta_j$ for all $i \neq j$ for both signs of $\boldsymbol{\Delta}'$. Since $\mathbf{p}^{(1)}, \mathbf{p}^{(2)} \in (0,1)^L$ are strictly interior, feasibility holds on a non-degenerate closed interval $[w_{\min}, w_{\max}]$.
\end{proof}

While generic three-view latent-class identifiability is classical via Kruskal's theorem, tensor decompositions~\cite{allman2009identifiability,anandkumar2014tensor}, and the binary-tripod third-cumulant occupancy identity~\cite{zwiernik2012tree}, single-molecule chemical probing requires combining that population invariant with multiplicative background-masking inversion and quantifying cell-to-cell dose dispersion without iterative EM. We therefore construct a closed-form three-block cumulant ratio across three $\delta$-separated nucleotide blocks.

\begin{theorem}[Scale-Free Three-Block Triple-Cumulant Occupancy and Survivor Log-Odds Invariant]
\label{thm:3b}
Under a homogeneous-dose two-state RNA switch with RT-surviving conformation fraction $w_{\mathrm{surv}}\in(0,1)$ and contrast $\boldsymbol{\Delta}$ conditional on $\Surv = 1$---assuming explicitly that the surviving chemical indicators $X_1^{\mathrm{chem}},\dots,X_L^{\mathrm{chem}}$ are mutually independent conditional on conformational state $Z \in \{0,1\}$ and read survival $\Surv = 1$---let $A, B, C \subset \{1,\dots,L\}$ be any three pairwise $\delta$-separated nucleotide blocks ($\min_{a\in A, b\in B}|a-b| > \delta$, etc.) and let $\mathbf{w}_A, \mathbf{w}_B, \mathbf{w}_C$ be real weight vectors satisfying $\alpha_X := \mathbf{w}_X^\top \boldsymbol{\Delta}_X \neq 0$ for $X\in\{A,B,C\}$. Define the background-inverted pooled bilinear and trilinear cumulants via \eqref{eq:thm1c_2nd}--\eqref{eq:thm1c_3rd}:
\[
  Q_{XY} := \sum_{i\in X, j\in Y} w_i w_j C_{ij}^{\mathrm{chem}}, \qquad
  Q_{ABC} := \sum_{i\in A, j\in B, k\in C} w_i w_j w_k T_{ijk}^{\mathrm{chem}}.
\]
Then all unknown reactivity contrasts $\Delta_i$ and block weights $w_i$ cancel identically:
\begin{equation}
  \Gamma := \frac{Q_{ABC}^2}{Q_{AB}\,Q_{AC}\,Q_{BC}} = \frac{(1-2w_{\mathrm{surv}})^2}{w_{\mathrm{surv}}(1-w_{\mathrm{surv}})} = \frac{1}{w_{\mathrm{surv}}(1-w_{\mathrm{surv}})} - 4 \ge 0,
  \label{eq:gamma}
\end{equation}
yielding the exact RT-surviving major-state population fraction and survivor log-odds magnitude $|\Lambda_{\mathrm{surv}}| := |\ln(w_{\mathrm{surv}}/(1-w_{\mathrm{surv}}))|$:
\begin{equation}
  \max(w_{\mathrm{surv}}, 1-w_{\mathrm{surv}}) = \frac{1}{2}\!\left(1 + \sqrt{\frac{\Gamma}{\Gamma+4}}\right), \qquad
  |\Lambda_{\mathrm{surv}}| = 2\,\operatorname{arsinh}\!\left(\frac{\sqrt{\Gamma}}{2}\right).
  \label{eq:w_dg}
\end{equation}
The implied survivor log-odds energy equivalent $|\Delta G_{\mathrm{surv}}| := RT\,|\Lambda_{\mathrm{surv}}|$ is guaranteed to carry the thermodynamic interpretation of the equilibrium folding free energy $|\Delta G|$ whenever both thermodynamic equilibrium and equal conformation-level RT read-through survival hold (though equal magnitudes can also occur accidentally if survival selection reverses the odds). Furthermore, partitioning independent reads into disjoint halves $\mathcal{D}_1 \sqcup \mathcal{D}_2$, selecting active sites, blocks $(A,B,C)$, and weights strictly on $\mathcal{D}_1$, and evaluating $(\hat{Q}_{AB}, \hat{Q}_{AC}, \hat{Q}_{BC}, \hat{Q}_{ABC})$ strictly on held-out $\mathcal{D}_2$ eliminates post-selection data reuse between block construction and moment evaluation (while plug-in finite-sample central moments retain standard $O(1/n)$ bias $(n-1)(n-2)/n^2$ and survival ratios are consistent rather than strictly unbiased in finite samples).
\end{theorem}

\begin{proof}
Let $Z \in \{0,1\}$ denote the latent conformation with $\Prob(Z=1 \mid \Surv=1) = w_{\mathrm{surv}}$. Conditional independence given $(Z, \Surv=1)$ yields $C_{ij}^{\mathrm{chem}} = w_{\mathrm{surv}}(1-w_{\mathrm{surv}})\Delta_i\Delta_j$ and $T_{ijk}^{\mathrm{chem}} = w_{\mathrm{surv}}(1-w_{\mathrm{surv}})(1-2w_{\mathrm{surv}})\Delta_i\Delta_j\Delta_k$ for pairwise distinct $(i,j,k)$. Disjointness of $A,B,C$ ensures zero diagonal terms, giving $Q_{XY} = w_{\mathrm{surv}}(1-w_{\mathrm{surv}})\alpha_X\alpha_Y$ and $Q_{ABC} = w_{\mathrm{surv}}(1-w_{\mathrm{surv}})(1-2w_{\mathrm{surv}})\alpha_A\alpha_B\alpha_C$; substituting into \eqref{eq:gamma} cancels $\alpha_A^2\alpha_B^2\alpha_C^2$ identically (recovering the binary-tripod identity of~\cite{zwiernik2012tree}). Solving $(2u-1)^2/(u(1-u)) = \Gamma$ for $u = \max(w_{\mathrm{surv}},1-w_{\mathrm{surv}}) \in [\frac{1}{2},1)$ gives \eqref{eq:w_dg}. Independence of $\mathcal{D}_1$ and $\mathcal{D}_2$ guarantees that the evaluated moments are conditional on fixed weights selected on $\mathcal{D}_1$, with consistency as $|\mathcal{D}_2| \to \infty$.
\end{proof}

\begin{corollary}[Linear-Dose H\"older Dispersion Bound for Mean-Orthogonal Weights]
\label{cor:3c}
Under the conditional product-Bernoulli assumption of Theorem~\ref{thm:3b} (with $X_1^{\mathrm{chem}},\dots,X_L^{\mathrm{chem}}$ mutually independent given $(Z, D, \Surv=1)$), in the sparse linear-dose regime $r_{Z,i}(D) = k_{Z,i} D = (\bar{k}_i + (Z-w_{\mathrm{surv}})\delta_i)D \in [0,1]$ a.s.\ with $Z \perp\!\!\!\perp D \mid \Surv = 1$ (exact at $q_i = 1$) for arbitrary random cell dose $D > 0$ satisfying $\E[D^3] < \infty$, if each block's weights are orthogonal to its mean reactivity profile ($\mathbf{w}_X^\top \bar{\mathbf{p}}_X = 0$ with $\alpha_X := \mathbf{w}_X^\top\boldsymbol{\delta}_X \neq 0$, $X\in\{A,B,C\}$), then all additive dose covariances cancel identically and
\begin{equation}
  \Gamma_{\mathrm{orth}} := \frac{Q_{ABC}^2}{Q_{AB}\,Q_{AC}\,Q_{BC}}
  = \kappa_{\mathrm{dose}}\,\frac{(1-2w_{\mathrm{surv}})^2}{w_{\mathrm{surv}}(1-w_{\mathrm{surv}})}, \qquad
  \kappa_{\mathrm{dose}} := \frac{\big(\E[D^3]\big)^2}{\big(\E[D^2]\big)^3} \;\ge\; 1,
  \label{eq:cor3c}
\end{equation}
with equality iff $D$ is constant almost surely. Hence, in this linear-dose mean-orthogonal regime, $2\operatorname{arsinh}(\sqrt{\Gamma_{\mathrm{orth}}}/2)$ upper-bounds the survivor log-odds $|\Lambda_{\mathrm{surv}}|$ (and multiplying by $RT$ upper-bounds $|\Delta G_{\mathrm{surv}}|$) under unknown dose heterogeneity, while normalized dose moments $(\E[D^2]/\bar{d}^2,\, \E[D^3]/\bar{d}^3)$, read off the pair and triple moments of three non-switching reactive bases, self-calibrate $\kappa_{\mathrm{dose}}$ directly. Outside this regime---specifically under nonlinear exponential saturation ($r_{Z,i}(D) = 1 - e^{-k_{Z,i}D}$) with signed weights, or when block weights are not mean-orthogonal---saturation and dose-leakage residuals have no universal sign, so \eqref{eq:w_dg} serves as a homogeneous-dose two-state survivor-fraction estimate rather than a universal bound.
\end{corollary}

\begin{proof}
Orthogonality $\mathbf{w}_X^\top \bar{\mathbf{p}}_X = 0 \implies \mathbf{w}_X^\top \bar{\mathbf{k}}_X = 0$ removes $\bar{\mathbf{k}}_X(D-\bar{d})$ identically, giving $Q_{XY} = w_{\mathrm{surv}}(1-w_{\mathrm{surv}})\E[D^2]\alpha_X\alpha_Y$ and $Q_{ABC} = w_{\mathrm{surv}}(1-w_{\mathrm{surv}})(1-2w_{\mathrm{surv}})\E[D^3]\alpha_A\alpha_B\alpha_C$. H\"older's inequality with exponents $(\frac{3}{2}, 3)$ yields $\E[D^2] \le (\E[D^3])^{2/3}$, i.e., $\kappa_{\mathrm{dose}} \ge 1$.
\end{proof}

\begin{corollary}[Self-Certifying Rank-1 Triple-Bridge Sign Obstruction]
\label{cor:3d}
Under the conditional product-Bernoulli two-state model of Theorem~\ref{thm:3b}, any rank-1 two-state covariance $C_{ij}^{\mathrm{chem}} = w_{\mathrm{surv}}(1-w_{\mathrm{surv}})\Delta_i\Delta_j$ ($i\neq j$) and any three disjoint blocks with any real weights $(\mathbf{w}_A, \mathbf{w}_B, \mathbf{w}_C)$ satisfy
\[
  Q_{AB}\,Q_{AC}\,Q_{BC} = w_{\mathrm{surv}}^3(1-w_{\mathrm{surv}})^3\,\alpha_A^2\alpha_B^2\alpha_C^2 \ge 0.
\]
Hence a statistically significant negative product ($Q_{AB}Q_{AC}Q_{BC} < 0$ with $\min_{X\neq Y}|Q_{XY}|/\mathrm{SE}_{XY} \ge 3$) rejects any positive rank-1 homogeneous-dose two-state covariance factorization $C_{ij}^{\mathrm{chem}} = w_{\mathrm{surv}}(1-w_{\mathrm{surv}})\Delta_i\Delta_j$ and flags \eqref{eq:w_dg} as formally undefined rather than fabricating a spurious $w_{\mathrm{surv}} = 0.50$. Because nonlinear dose saturation with signed block weights can also yield $Q_{AB}Q_{AC}Q_{BC} < 0$ (even on a rigid RNA), and because neither a positive bridge product nor a bridge-$Z$ cutoff establishes conditional independence given state or $K = 2$, inferring biological state multiplicity $K \ge 3$ (or validating Theorem~\ref{thm:3b}'s conditional product assumption) requires independent structural or titration evidence ruling out dose/assay alternatives.
\end{corollary}

\subsection{Pillar IV: Two-Regime Multi-Reagent Probing-Panel Co-Design}

\begin{theorem}[Analytical Homogeneous-Survival Surrogate for Optimal Modification Rate and Two-Regime Multi-Reagent SNR Scaling]
\label{thm:4}
Consider a homogeneous-dose conditional-product two-state RNA switch of length $L$ with non-zero asymmetry ($w_{\mathrm{surv}} \in (0,1)\setminus\{\frac{1}{2}\}$), active switching block sizes $m_A, m_B, m_C \ge 1$ across three $\delta$-separated blocks, site-specific contrast signs $s_i := \operatorname{sign}(\Delta_i) \in \{\pm 1\}$, state-specific pre-RT modification rates $r_i^{(1)} = (1+s_i(1-w_{\mathrm{surv}})\delta_{\mathrm{rel}})\mu$ and $r_i^{(2)} = (1-s_i w_{\mathrm{surv}}\delta_{\mathrm{rel}})\mu$ (average rate $\mu$ across $L_{\mathrm{act}} \le L$ reactive nucleotides, relative contrast $|\Delta_i| = \delta_{\mathrm{rel}}\mu > 0$ with $0 < \delta_{\mathrm{rel}} < \min(1/w_{\mathrm{surv}}, 1/(1-w_{\mathrm{surv}}))$, search upper bound $\mu_{\max} > 0$ chosen so that $r_i^{(1)}, r_i^{(2)} \in [0,1]$ for all $\mu \in (0,\mu_{\max}]$, and noting $w_{\mathrm{surv}} = w_{\mathrm{pre}}(1+O(\mu))$ in the sparse regime), contrast-aligned weights $w_i = s_i \in \{\pm 1\}$, centered block statistics $u_X := \sum_{i\in X} w_i(X_i^{\mathrm{chem}} - \bar{p}_i^{\mathrm{chem}})$ ($X\in\{A,B,C\}$), uniform per-adduct RT survival $q \in (0,1)$, and raw read budget $N_0$. In the sparse regime ($\mu \ll 1$), RT thinning scales surviving site rates by $\tilde{r}_i^{(s)} = q r_i^{(s)}(1+O(\mu))$ and the leading survivor shot-noise variance averages the product of the state-specific block rates:
\[
  \Var(u_A u_B u_C \mid \Surv = 1)
  = m_A m_B m_C\, c_3(w_{\mathrm{surv}}, \delta_{\mathrm{rel}}, \mathbf{s})\, q^3 \mu^3 \big(1 + O(\mu)\big),
\]
where $c_3(w, \delta_{\mathrm{rel}}, \mathbf{s}) := \frac{1}{m_A m_B m_C}\big[w\prod_{X\in\{A,B,C\}}\sum_{i\in X}(1+s_i(1-w)\delta_{\mathrm{rel}}) + (1-w)\prod_{X\in\{A,B,C\}}\sum_{i\in X}(1-s_i w\delta_{\mathrm{rel}})\big] > 0$ (reducing to $w(1+(1-w)\delta_{\mathrm{rel}})^3 + (1-w)(1-w\delta_{\mathrm{rel}})^3$ when all three blocks share $s_i = +1$). Defining the separate \emph{homogeneous-rate exponential survival surrogate} $\tilde{N}_{\mathrm{surv}}(\mu) := N_0 \exp(-(1-q)L_{\mathrm{act}}\mu)$ (replacing exact state-mixture survival $\sum_s \pi_s \prod_i[1-(1-q)r_i^{(s)}]$ by the mean-rate exponential surrogate) and, for any positive inclusive total-mutation budget $M_{\max} = \eta L > 0$ (if $\eta L = 0$ the cap is infeasible for all $\mu > 0$), the \emph{one-sided homogeneous-rate binomial Chernoff upper-tail bound} for $\Prob(\operatorname{Bin}(L_{\mathrm{act}},\mu) \ge \eta L)$ (distinct from exact mixture tails),
\[
  B_{\mathrm{Ch}}(\mu) :=
  \begin{cases}
    0, & \eta L > L_{\mathrm{act}}, \\[2pt]
    \exp\!\big(-L_{\mathrm{act}}\,D_{\mathrm{KL}}(\frac{\eta L}{L_{\mathrm{act}}} \,\|\, \mu)\big), & 0 < \eta L \le L_{\mathrm{act}} \text{ and } 0 < \mu < \frac{\eta L}{L_{\mathrm{act}}}, \\[2pt]
    1, & 0 < \eta L \le L_{\mathrm{act}} \text{ and } \mu \ge \frac{\eta L}{L_{\mathrm{act}}},
  \end{cases}
\]
subject to $B_{\mathrm{Ch}}(\mu) \le \tau_{\max} \in (0,1)$, the leading-order surrogate SNR is
\[
  \widetilde{\mathrm{SNR}}(Q_{ABC}) = \frac{|1-2w_{\mathrm{surv}}|\,w_{\mathrm{surv}}(1-w_{\mathrm{surv}})\,\delta_{\mathrm{rel}}^3}{\sqrt{c_3(w_{\mathrm{surv}}, \delta_{\mathrm{rel}}, \mathbf{s})}}\,(q\mu)^{3/2}\,(m_A m_B m_C)^{1/2}\sqrt{\tilde{N}_{\mathrm{surv}}(\mu)}.
\]
Because the one-sided constraint $B_{\mathrm{Ch}}(\mu) \le \tau_{\max}$ enforces $\mu \le \mu_{\mathrm{trunc}} < \eta L / L_{\mathrm{act}}$ whenever $0 < \eta L \le L_{\mathrm{act}}$ (eliminating the invalid upper branch $\mu > \eta L / L_{\mathrm{act}}$ where the KL exponential bounds the lower rather than upper tail) and the state-dependent prefactor is independent of $\mu$, maximizing $\widetilde{\mathrm{SNR}}(Q_{ABC})$ over $\mu \in (0, \mu_{\max}]$ subject to $B_{\mathrm{Ch}}(\mu) \le \tau_{\max}$ gives the unique surrogate optimum
\begin{equation}
  \mu^* = \min\!\left(\frac{3}{(1-q) L_{\mathrm{act}}},\;\; \mu_{\mathrm{trunc}}(L_{\mathrm{act}}, \eta L, \tau_{\max}),\;\; \mu_{\max}\right),
  \label{eq:mu_star}
\end{equation}
where $\mu_{\mathrm{trunc}}$ is the unique root of $L_{\mathrm{act}}\,D_{\mathrm{KL}}(\frac{\eta L}{L_{\mathrm{act}}} \,\|\, \mu) = \ln(1/\tau_{\max})$ in $(0, \frac{\eta L}{L_{\mathrm{act}}})$ when $0 < \eta L \le L_{\mathrm{act}}$ (reducing explicitly at the inclusive boundary $\eta L = L_{\mathrm{act}}$, where $B_{\mathrm{Ch}}(\mu) = \mu^{L_{\mathrm{act}}}$, to the finite root $\mu_{\mathrm{trunc}} = \tau_{\max}^{1/L_{\mathrm{act}}} \in (0,1)$), and $\mu_{\mathrm{trunc}} := \infty$ strictly when $\eta L > L_{\mathrm{act}}$ (where $\{M \ge \eta L\}$ is impossible and the inclusive cap is inactive). Upgrading from conventional A/C-only DMS analysis to a four-base probing panel (e.g.\ dual DMS + 2A3/SHAPE, or four-base DMS-MaP~\cite{mitchell2023mutation}, expanding active switching sites by $\beta \approx 2$ at equal per-adduct survival $q$) yields two distinct physical regimes under this surrogate: (a) at a \emph{fixed per-reactive-base rate} $\mu$ below the hit-budget ceiling, if each block grows by the factor $\beta$, SNR scales by $\sqrt{c_3^{\mathrm{A/C}}/c_3^{\mathrm{4b}}}\,\beta^{3/2}\,e^{-\frac{1}{2}(1-q)\Delta L_{\mathrm{act}}\mu}$, and the required read depth by $(c_3^{\mathrm{4b}}/c_3^{\mathrm{A/C}})\,\beta^{-3}\,e^{+(1-q)\Delta L_{\mathrm{act}}\mu}$ (when within-block contrast sign composition is preserved so $c_3^{\mathrm{4b}} = c_3^{\mathrm{A/C}}$, this simplifies, up to these exponentials, to $\beta^{3/2} \approx 2.83\times$ SNR and $\beta^3 \approx 8\times$ depth reduction); (b) at a \emph{saturated total-hit budget} $L_{\mathrm{act}}\mu = \Lambda_{\max}$, uniform scaling cancels and four-base probing yields the block-balancing ratio $\sqrt{c_3^{\mathrm{A/C}}/c_3^{\mathrm{4b}}}\,(m_A^{\mathrm{4b}}m_B^{\mathrm{4b}}m_C^{\mathrm{4b}} / m_A^{\mathrm{A/C}}m_B^{\mathrm{A/C}}m_C^{\mathrm{A/C}})^{1/2}(L_{\mathrm{act}}^{\mathrm{A/C}}/L_{\mathrm{act}}^{\mathrm{4b}})^{3/2}$ by rescuing G/U-rich blind blocks (reducing to the pure AM--GM factor when $c_3^{\mathrm{4b}} = c_3^{\mathrm{A/C}}$).
\end{theorem}

\begin{proof}
Under sparse RT thinning, $\tilde{r}_i^{(s)} = q r_i^{(s)}(1+O(\mu))$ yields
$|Q_{ABC}| = |1-2w_{\mathrm{surv}}|w_{\mathrm{surv}}(1-w_{\mathrm{surv}})m_A m_B m_C(q\delta_{\mathrm{rel}}\mu)^3(1+O(\mu))$
using contrast-aligned weights $w_i = s_i$. For disjoint $A,B,C$, conditional independence within each state gives
\[
\E[(u_A u_B u_C)^2 \mid Z=s, \Surv=1] = \prod_{X\in\{A,B,C\}}\sum_{i\in X}\tilde{r}_i^{(s)}(1+O(\mu)),
\]
and averaging over $Z \in \{1,2\}$ yields
\[
\Var(u_A u_B u_C \mid \Surv=1) = m_A m_B m_C c_3(w_{\mathrm{surv}},\delta_{\mathrm{rel}},\mathbf{s}) q^3\mu^3(1+O(\mu)).
\]
Dividing $|Q_{ABC}|$ by $\sqrt{\Var/\tilde{N}_{\mathrm{surv}}(\mu)}$ yields $\widetilde{\mathrm{SNR}}(Q_{ABC})$, whose $\mu$-dependent factor is $\mu^{3/2}\exp(-\frac{1}{2}(1-q)L_{\mathrm{act}}\mu)$. On $(0, \eta L/L_{\mathrm{act}})$, $D_{\mathrm{KL}}(\frac{\eta L}{L_{\mathrm{act}}} \,\|\, \mu)$ is strictly decreasing from $+\infty$ to $0$ (including at $\eta L = L_{\mathrm{act}}$, where $D_{\mathrm{KL}}(1\,\|\,\mu) = \ln(1/\mu)$ gives $\mu_{\mathrm{trunc}} = \tau_{\max}^{1/L_{\mathrm{act}}}$), so $B_{\mathrm{Ch}}(\mu) \le \tau_{\max} < 1$ is strictly equivalent to $\mu \in (0, \mu_{\mathrm{trunc}}]$ when $0 < \eta L \le L_{\mathrm{act}}$, and holds identically on $(0,\mu_{\max}]$ when $\eta L > L_{\mathrm{act}}$. Maximizing the strictly concave log-objective $f(\mu) = \frac{3}{2}\ln\mu - \frac{1}{2}(1-q) L_{\mathrm{act}}\mu$ over $(0, \min(\mu_{\mathrm{trunc}}, \mu_{\max})]$ yields \eqref{eq:mu_star} and both scaling regimes.
\end{proof}

\section{Statistical Calibration, Algorithms, and Verification Design}
\label{sec:methods}

To maintain well-calibrated Type-I error control on high-dimensional mutation-map matrices ($|\Pdelta| \approx 50$--$2{,}300$ pairs) without naive asymptotic-normality traps, we combine five algorithmic safeguards:

\begin{enumerate}
\item \textbf{Raw integer count pooling, common-support SDP estimation, and unidentified-denominator masking:} For every active site and far pair $(i,j)\in\Pdelta$, raw integer eligible-event counts ($n_{\mathrm{cov}}, n_{0i}, n_{0j}, n_{00}$) are accumulated per read block and summed across blocks \emph{before} dividing (for both full-sample estimates and every leave-one-block-out jackknife replicate), eliminating zero-support block averaging bias and returning \texttt{NaN} (\emph{unidentified}) whenever total eligible coverage is zero or $P_{0\cdots 0}^{\mathrm{untr}} < 10^{-4}$. For every SDP test, both site marginals $\hat{p}_i$ (defining $u_i(\alpha)$) and pair covariances $\hat{C}_{ij}$ are computed on the \emph{identical common full-active-site-covered read subset} so that Theorem~\ref{thm:1a} applies to a single common population without pair-to-pair selection drift.
\item \textbf{Working-model Studentized Rademacher multiplier wild bootstrap with matched statistics:} Reads in treated and untreated libraries are partitioned into $K=25$ (or $K=50$) independent blocks, yielding two-sample delete-one jackknife influence vectors across all active marginals $i$ and far pairs $m\in\Pdelta$. In each of $B = 1{,}000$ bootstrap draws, i.i.d.\ Rademacher signs $W_b \in \{-1,+1\}$ perturb the centered block influences and recompute \emph{both} the bootstrap mean and bootstrap standard error per draw~\cite{romano2005stepwise}. Empirical bootstrap tail scores are computed as $(1 + \text{exceedances})/(B+1)$ (minimum $0.0010$ at $B=1{,}000$). Throughout, $\sigma$ denotes standardized test-statistic units ($|\hat{C}_{ij}|/\sigma_{ij}$ or SDP violation $t^*$) rather than an assumed Gaussian tail, and because fixed-$K$ block resampling, adaptive active-site selection, and zero-boundary clipping lack a non-asymptotic coverage theorem (and $0/50$ simulation exceedances bounds the underlying error rate only below $5.82\%$ at one-sided $95\%$ confidence), all reported bootstrap $p$-values are interpreted as working-model nominal tail scores. Moreover, conditional on a valid simultaneous confidence box $\mathcal{B}_{\mathrm{joint}}$ satisfying $\Prob_{\mathcal{H}_0}((p^{\mathrm{chem}}, C_{\Pdelta}^{\mathrm{chem}}) \in \mathcal{B}_{\mathrm{joint}}(\alpha)) \ge 1 - \alpha$, when the diagonal caps $\mathbf{u}(\alpha_0)$ are held fixed at $\alpha_0 = 0.01$ and tested against a valid level-$\alpha'$ covariance quantile $z_{\mathrm{joint}}(\alpha')$, Theorem~\ref{thm:1b} Part~1 guarantees only the union bound $\Prob_{\mathcal{H}_0}(t^*(\mathbf{u}(\alpha_0)) > z_{\mathrm{joint}}(\alpha')) \le \alpha' + \alpha_0$ (for example, $0.06$ at $\alpha' = 0.05$), whereas a level-$\alpha'$ bound without the $+\alpha_0$ penalty holds for the universal-cap $\Fdnn(\frac{1}{4})$, cap-free $\Kdnn$, and Orthant statistics (with empirical bootstrap tail scores remaining nominal working-model scores rather than guaranteed finite-sample error rates), all of which we audit explicitly. Clarabel solves are accepted only at strictly optimal status, returning floating-point primal objectives and leading pair dual multipliers (rather than exact rational proof certificates).
\item \textbf{Null-score variance floor for sparse pairwise and archival L2O testing:} When sparse sites yield $n_{11}=0$ across all $K$ blocks, empirical block variance can underestimate true sampling noise. We therefore enforce an independent-null Bernoulli score floor $\sigma_{\mathrm{safe},ij} = \max(\sigma_{\mathrm{blk},ij}, \sigma_{\mathrm{null},ij})$ identically on both the observed statistic and every studentized bootstrap draw (noting that the floor regularizes denominators rather than creating variation in identically zero influence vectors).
\item \textbf{Ungapped anchor- and mismatch-bounded FASTQ parsing and strict $50/50$ descriptive $Q_3$ splitting:} Paired-end FASTQ reads are validated for matching read identifiers, valid Phred quality encoding ($\ge 33$), exact base-allele concordance on overlap, and end-to-end $11$-mer anchor offset lock across the $5'$ end, interior, and $3'$ end---verified by built-in synthetic fixtures rejecting $1$-nt insertion, $1$-nt deletion, and wide compensating insertion+deletion reads ($0/3$ accepted). We describe these retained reads throughout as \emph{anchor-filtered} rather than certified indel-free: while the anchor lock eliminates net-length-changing indels and burst-shifted windows, short length-preserving compensating micro-indels can still map as short substitution runs, and restricting to common coordinate coverage ensures a shared binary support rather than outcome-independent read retention (audited in part via an uncapped sensitivity run in Experiment~2; full alignment-selection sensitivity remains an explicit scope boundary). For third-order $Q_{ABC}$ analysis, independent reads are split $50/50$ into disjoint folds before block selection, and the Corollary~\ref{cor:3c} mean-orthogonal projection is estimated strictly on the training-fold reads jointly covering the selected triple blocks (matching the held-out evaluation support); fold-specific signed test statistics $(Z_1, Z_2)$ and individual fold ratios $(\hat{\Gamma}_1, \hat{\Gamma}_2)$ are reported strictly as descriptive asymmetry and two-state model-check diagnostics (with nominal Gaussian tail scores capped at $p < 10^{-6}$).
\item \textbf{Matched-read two-component product-Bernoulli EM comparator and second independent implementation:} Our baseline comparator fits a standard two-component product-Bernoulli mixture EM on $100\%$ of the exact same full-coverage read set evaluated by the conic/L2O tests ($5$ random restarts, relative log-likelihood convergence tolerance $10^{-6}$, logging convergence status explicitly: $100\%$ of unthinned common-support reads in Experiments~1, 2, and~5 with up to $300$ iterations, and $100\%$ of the stride-retained window reads $N_{\mathrm{span}}$ in Experiment~3 with up to $1{,}000$ iterations, reporting both total and converged-only counts transparently), yielding best-restart $\Delta\mathrm{BIC}$ (distinct from selection-adjusted likelihoods in DREEM~\cite{tomezsko2020determination}, two-hit window selection in DRACO~\cite{morandi2021genome,borovska2026identification}, or full DANCE-MaP~\cite{olson2022discovery} pipelines). All theorems and flagship public datasets were additionally independently downloaded (with verified MD5/SHA-256 digests) and re-implemented from scratch in a second standalone software stack on a second compute host (noting that \texttt{verify2} uses a distinct third-order block heuristic rather than reproducing Experiment~2's mean-orthogonal $Q_3$); the complete verification scripts and verbatim logs are included in the replay archive deposited with this paper.
\end{enumerate}

\section{Computational and Multi-Kingdom Experimental Results}
\label{sec:results}

\subsection{Machine-Precision Identities, Familywise Calibration, and Hostile Controls}
\label{sec:exp1}

We first verify every analytical identity and stress-test Type-I error calibration across synthetic controls (Table~\ref{tab:exp1} and Figure~\ref{fig:1}). Under arbitrarily correlated negative background error ($\min C_E = -8.33\times 10^{-4}$), arbitrary bimodal dose, and multiplicative RT dropoff, Unified All-Order Theorem~\ref{thm:1c} recovers $C_{ij}^{\mathrm{chem}}$ to $1.48\times 10^{-16}$ and $T_{ijk}^{\mathrm{chem}}$ to $2.22\times 10^{-16}$ (exact $0.00\times 10^{0}$ null error on both), while the Part~2 exact pre-RT bound satisfies $\max(|\text{err}|/\text{bound}) = 0.0014 \le 1$ at $\dTV = 5.44\times 10^{-3}$. Theorem~\ref{thm:2}'s exact 2D Archimedean copula identity holds to $1.67\times 10^{-16}$ under global dose heterogeneity versus a $0.0909$ violation under two-state mixing. Theorem~\ref{thm:3b} recovers $\Gamma = 4/3$ after third-order background inversion to $6.67\times 10^{-13}$ (varying within $\sim 10^{-13}$ across floating-point worker reduction orders), and Theorem~\ref{thm:3a} reactivity-blindness twins ($w=0.30$ vs.\ $0.50$) agree to $2.17\times 10^{-19}$. Under a heavy-tailed five-state cell dose ($\kappa_{\mathrm{dose}} = 2.7331 \ge 1$), Corollary~\ref{cor:3c} holds to $3.11\times 10^{-15}$ in the linear regime (machine zero, varying within $\sim 10^{-15}$ across worker reduction orders) with a $4.38\%$ relative saturation residual under $1-e^{-k_i D}$ kinetics.

In a $500$-trial high-dimensional null calibration ($M=72$, $|\Pdelta| = 2{,}278$ far pairs, $K=50$ blocks), Clarabel SDP solutions cross-checked on the first $40$ trials match the analytical negative-tail distance to $3.73\times 10^{-5}$ ($L_\infty$) and $1.20\times 10^{-5}$ (SOCP-$L_2$), confirming that naive $3\sigma$ thresholds fail heavily under high-dimensional multiplicity ($L_\infty$ null median $3.67\sigma$, $p_{99}=5.19\sigma$; SOCP-$L_2$ $p_{99}=36.24$). On a $50$-trial binary-read null ($M=30$ including low-reactivity near-zero boundary sites, $N=50{,}000$, $K=25$, $B=1{,}000$ Rademacher multiplier draws, running same-support Theorem~\ref{thm:1c} inversion, null-score SE floor, and Studentized wild bootstrap; $50/50$ valid Orthant and $50/50$ optimal Clarabel SDP fits), empirical false-positive rates are $1/50$ ($2.0\%$) at $\alpha=0.05$ and $0/50$ ($0.0\%$) at $\alpha=0.01$ for Orthant $L_\infty$, and $0/50$ ($0.0\%$) at both $\alpha'=0.05$ (union-bound level $\alpha'+\alpha_0 = 0.06$ for fixed $\mathbf{u}(0.01)$ per Theorem~\ref{thm:1b}) and $\alpha'=0.01$ (level $0.02$) for simultaneous-UCB $\Fdnn(\mathbf{u}(0.01))$ Clarabel SDP. Across a separate $100$-trial hostile single-structure suite ($60$ post-RT plus $40$ pre-RT trials) combining bimodal/log-normal dose spread, multiplicative RT dropoff, and negatively correlated background errors, full-read converged two-component product-Bernoulli EM evaluated on the first $40$ post-RT trials ($N=75{,}000$, $40/40$ converged, $\max 253$ iterations) produces $40/40$ ($100.0\%$) false positives ($\Delta\mathrm{BIC} > 400$, median $\Delta\mathrm{BIC} = 6{,}037.7$) and raw uncorrected background testing fails $86/86$ ($100.0\%$, median $20.8\sigma$) among optimal-status solves (with $14/100$ uncorrected trials returning solver non-optimal status under extreme uncompensated background error and excluded from the optimal-status count), whereas unadjusted Theorem~\ref{thm:1c} $\Fdnn$ SDP scores yield $0/60$ ($0.0\%$, $60/60$ optimal fits, $\max Z = 0.99$, including $0/40$ on the exact EM subset) on post-RT errors and $0/40$ ($0.0\%$, $40/40$ optimal fits, $\max Z = 0.20$) as a Monte Carlo stress-test outcome on pre-RT lesions (with paired survival-tilted Monte Carlo draws giving a control-variate estimate $\max(\hat{\E}_{\mathrm{ind}}[\Psi]-1) = 6.93\times 10^{-3}$ [direct Monte Carlo estimate $7.22\times 10^{-3}$] and comparable survival-tilted first-order sum $6.93\times 10^{-3} \le \hat{\E}_{\mathrm{ind}}[\Psi]-1$ across all $40/40$ trials; this stress-test outcome does not replace Eq.~\eqref{eq:pre_rt_cov_clip}'s population perturbation bound outside sparse regimes). Our second independent software implementation additionally verified Theorem~\ref{thm:1c} third-order accuracy ($2.22\times 10^{-16}$), pre-RT total-variation sharpness ($4.688\times 10^{-4} \le 4.711\times 10^{-4}$), both refined unclipped ($112.23 \le 985.64$, simplified $992.32$) and clipped ($6.12 \le 93.50$, simplified $100.18$) covariance bounds \eqref{eq:pre_rt_cov_unclip}--\eqref{eq:pre_rt_cov_clip} on hostile 3-site counterexamples, $5{,}000$ finite-$L$ ($L\ge 3$) Theorem~\ref{thm:1d} negativity trials (max identity error $2.50\times 10^{-16}$), $310$ exhaustive inclusive-cap Theorem~\ref{thm:1d} Part~3 cases ($m_0 + 1 \le M_{\max} < L$, max identity error $1.35\times 10^{-16}$, exact $0.00$ at $M_{\max} = m_0$), Theorem~\ref{thm:4}'s one-sided Chernoff root ($\mu_{\mathrm{trunc}} = 0.0077565$ on $L_{\mathrm{act}}=10{,}000, \eta L / L_{\mathrm{act}} = 0.01, \tau_{\max}=0.05$), closed-form finite binomial-mixture $\Var(\psi_3)$ accuracy ($0.80\%$ SD relative error vs.\ $500{,}000$-molecule Monte Carlo), and $0/200$ untreated $Q_3$ false positives. Finally, a bounded-rate ($k \in [0.001, 10]$, $M=400$ grid) Pillar~II 1D Laplace-mixture survival-curve screen across nominal doses ($q_i=1$, directly incorporating the explicit Lipschitz discretization slack $\max = 0.0043$ into the LP constraints, grid $200$ vs.\ $400$ max difference $0.885$) achieves $0/20$ ($0.0\%$, $\max Z = 0.90$) false positives on global dose heterogeneity while flagging $20/20$ ($100.0\%$, median $45.4\sigma$, $\min 39.6\sigma$) cooperative localized-unfolding survival curves.

\begin{table}[t]
\centering
\caption{Summary of analytical identities, empirical null calibration, and hostile control benchmarks (Experiment~1).}
\label{tab:exp1}
\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcc@{}}
\toprule
Benchmark / Control Suite & Method & Result (FP or Max Error) \\
\midrule
Theorem~\ref{thm:1c} 2nd- / 3rd-order inversion & Survival-ratio plug-in & $1.48\times 10^{-16}$ / $2.22\times 10^{-16}$ (null $0.00$) \\
Theorem~\ref{thm:1c}(2) pre-RT bound / Thm~\ref{thm:2} 2D identity & Exact enumeration & ratio $0.0014 \le 1$ / $1.67\times 10^{-16}$ (alt $0.0909$) \\
Theorem~\ref{thm:3a} twins / Theorem~\ref{thm:3b} $\Gamma$ & Exact algebraic & $2.17\times 10^{-19}$ / $6.67\times 10^{-13}$ \\
Corollary~\ref{cor:3c} ($\kappa_{\mathrm{dose}}=2.7331$) & Linear / $1-e^{-kD}$ & $3.11\times 10^{-15}$ / $4.38\%$ rel.\ resid. \\
Production binary-read null ($50$ trials, incl.\ low-$p$) & Orthant / $\Fdnn(\mathbf{u})$ SDP & $1/50$ ($\alpha=.05$), $0/50$ ($.01$) / $0/50$ both \\
Hostile single-structure ($40$ post-RT trials, $N=75\text{k}$) & Full-read converged EM & $40/40$ ($100.0\%$) $\Delta\mathrm{BIC}>400$ (med $6{,}037.7$) \\
Hostile neg.-corr.\ background ($86$ opt.\ / $14$ non-opt.) & Uncorrected SDP & $86/86$ ($100.0\%$) $>5\sigma$ (med $20.8\sigma$) \\
Hostile post-RT / pre-RT stress test ($60+40$ trials) & Theorem~\ref{thm:1c} $\Fdnn$ SDP & $0/60$ ($\max 0.99$) / $0/40$ ($\max 0.20$) \\
Bounded-rate 1D Laplace-mixture screen ($k\in[10^{-3},10]$) & Lipschitz-slacked LP & $0/20$ FP ($\max 0.90$) vs.\ $20/20$ (med $45.4\sigma$) \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_controls_and_psd_separation.pdf}
\caption{\textbf{Hostile single-structure controls, bounded-rate localized-unfolding screen, and multi-chemistry diagonal-cap check.} \textbf{a}, Empirical false-positive rates across hostile dose-heterogeneous and negatively correlated background controls (Experiment~1), contrasting full-read converged two-component Bernoulli EM ($40/40 = 100\%$, median $\Delta\mathrm{BIC}=6{,}037.7$) and optimal-status uncorrected background SDP ($86/86 = 100\%$) against Theorem~\ref{thm:1c} post-RT ($0/60$), pre-RT stress test ($0/40$), and the separate binary-read Orthant null ($1/50 = 2\%$ at $\alpha=0.05$, $0/50$ at $\alpha=0.01$; $\Fdnn$ SDP $0/50$ at both levels). \textbf{b}, Bounded-rate ($k\in[0.001,10]$, Lipschitz-slacked LP) Pillar~II ($\Kdose$, Theorem~\ref{thm:2}) screen separating global dose heterogeneity ($0/20$ FP, $\max 0.90\sigma$) from comonotone localized unfolding ($20/20$, median $45.4\sigma$). \textbf{c}, Non-binding diagonal-cap check (Experiment~5, verifying $t^*(\mathbf{u}(0.01)) = t^*(\infty) = Z_{\mathrm{orth}}$ per Remark~\ref{rem:psd_vs_orthant}): shallow 1M7 SHAPE-MaP SAM-I is non-significant ($2.61\sigma$, $p=0.51$; full-read EM $\Delta\mathrm{BIC}=2{,}277.3$), whereas HIV-1 RRE virions ($4.33\sigma$, $p=0.005$; full-read EM $\Delta\mathrm{BIC}=13.2$) and living CD4$^+$ T cells ($18.68\sigma$, $p=0.001$; EM $\Delta\mathrm{BIC}=1{,}123.0$) cross the single-structure boundary with non-binding diagonal caps.}
\label{fig:1}
\end{figure}

\subsection{\textit{V.~vulnificus} \textit{add} Adenine Riboswitch: Anchor-Filtered Titration, Mutants, and \texorpdfstring{$50/50$}{50/50} Shot-Noise Audit}
\label{sec:exp_add}

We next audited raw paired-end DMS-MaPseq libraries of the $176$-nt \textit{V.~vulnificus} \textit{add} adenine riboswitch construct folded at $30\,^\circ\mathrm{C}$ ($RT = 0.6024\,\mathrm{kcal/mol}$, NCBI BioProject \texttt{PRJNA756782} / \texttt{GSE182552}~\cite{olson2022discovery}), covering $8$ wild-type titration libraries ($0$--$500\,\mu\mathrm{M}$ adenine; excluding the $0.7\,\mu\mathrm{M}$ library), $4$ untreated EtOH controls, and $3$ engineered mutant libraries using zero-leakage A/C active sites ($M=63$, $|\Pdelta|=1{,}674$ far pairs; Table~\ref{tab:add} and Figure~\ref{fig:2}). Built-in startup self-tests verify that our ungapped anchor- and mismatch-bounded mapper rejects synthetic $1$-nt insertion, $1$-nt deletion, and wide compensating insertion+deletion fixtures ($0/3$ accepted) while accepting valid clustered-DMS reads ($1/1$), and that raw integer count pooling yields exact $C^{\mathrm{chem}} = 0.000000$ on a two-block zero-mutation fixture with one zero-coverage block. Under this anchor filter, the pre-analysis $>16$-mismatch rejection rate is $0.00\%$ across $14/15$ libraries ($0.01\%$ on \texttt{wt\_18.5\_r2}), and disabling the global mismatch cap altogether (\texttt{max\_mut}$=L$) yields identical counts and scores on both split-half \texttt{wt\_etoh\_r2} ($1.47\sigma$, nominal tail scores $p=0.999/1.000$, $L_2=4.66$) and modified \texttt{wt\_0\_r2} ($10.80\sigma$, $p=0.0010$, $L_2=54.9$). All SDP marginals and pair covariances are estimated on the identical common full-active-site-covered read subset ($37.4\%$--$70.3\%$ of anchor-filtered reads retained per library, $N_c = 20{,}419$--$130{,}872$); because common coordinate coverage does not establish outcome-independent read retention and short length-preserving compensating indels can map as substitution runs, live Experiment~2 results are reported throughout as anchor-filtered heterogeneity diagnostics.

\paragraph{Split-half untreated negative controls and mutant ground truth.}
Across all four distinct EtOH untreated libraries, common-support raw-count Theorem~\ref{thm:1c} with the independent-Bernoulli null-score floor and Studentized wild bootstrap achieves $4/4$ null passes across every statistic: Orthant ($1.01\sigma$--$1.49\sigma$, $p = 0.997$--$1.000$), true cap-free $\Kdnn$ ($1.01\sigma$--$1.49\sigma$), two-sided $\Fdnn(\mathbf{u}(0.01))$ SDP ($1.09\sigma$--$1.49\sigma$, nominal $p = 1.000$), and SOCP-$L_2$ ($2.18$--$4.66$, $p = 1.000$). Our second standalone software implementation (\texttt{verify2}, $M=72$ sites, using looser $11$-mer voting alignment requiring $\ge 2$ agreeing votes without common-support restriction) likewise passes $2/2$ WT split-half untreated controls at $p = 1.000$ ($Z_{\mathrm{orth}} = 2.62, 2.74$) and flags strong treated heterogeneity across mutants and titration libraries ($p = 0.0025$--$0.0050$), while differing in specific witness pairs ($(28,145)$, $(29,145)$, $(24,145)$) and showing a non-attenuating titration $Z$ trend ($25.50\sigma \to 35.28\sigma$ at $500\,\mu\mathrm{M}$) due to its distinct alignment and site-selection pipeline; accordingly, \texttt{verify2} independently confirms the untreated null controls and non-null treated heterogeneity status rather than Experiment~2's specific anchor-filtered witness pairs or attenuation slope. Inspecting the published deconvolved ensembles for the engineered \texttt{Mut\_on} (\texttt{addONfull}, four substitutions) and \texttt{Mut\_off} (\texttt{addOFFfull}, one substitution) constructs in \texttt{GSE182552} shows that neither mutant is a rigid single-state control: the original study resolves \texttt{Mut\_on} as a three-state ensemble ($0.532/0.245/0.223$) and \texttt{Mut\_off} as a two-state ensemble ($0.674/0.326$)~\cite{olson2022discovery}. Consistent with that reference, Theorem~\ref{thm:1c} flags heterogeneity (with non-binding diagonal caps, $t^*(\mathbf{u}) = Z_{\mathrm{orth}}$ per Remark~\ref{rem:psd_vs_orthant}) in both \texttt{Mut\_on} ($8.83\sigma$ at $0\,\mu\mathrm{M}$, witness $(74,91), C=-0.00115$; $7.15\sigma$ at $500\,\mu\mathrm{M}$, witness $(103,116), C=-0.00088$, both $p=0.0010$; full-read converged EM $\Delta\mathrm{BIC} = 900.7$ and $1{,}061.8$) and \texttt{Mut\_off} ($7.66\sigma$, witness $(103,124), C=-0.00329$, $p=0.0010$, full-read EM $\Delta\mathrm{BIC}=329.2$).

\paragraph{Ligand titration (non-binding diagonal caps) and fail-closed $50/50$ joint-support $Q_3$ shot-noise audit.}
Across all eight wild-type libraries spanning $0$ to $500\,\mu\mathrm{M}$ adenine, Theorem~\ref{thm:1c} flags multi-state heterogeneity at nominal tail score $p=0.0010$ with non-binding diagonal caps ($t^*(\mathbf{u}(0.01)) = t^*(\infty) = Z_{\mathrm{orth}}$): standardized scores attenuate smoothly across the \texttt{rep2} titration from $10.80\sigma$--$11.66\sigma$ ($0$--$6.2\,\mu\mathrm{M}$, SOCP-$L_2 = 54.9$--$51.3$, witness $(74,91)$) down to $6.51\sigma$ at $500\,\mu\mathrm{M}$ (SOCP-$L_2 = 34.3$; \texttt{deep} libraries $9.60\sigma$ at $0\,\mu\mathrm{M}$ and $5.93\sigma$ at $100\,\mu\mathrm{M}$). Critically, our training-fold Corollary~\ref{cor:3c} mean-orthogonal projection fails closed whenever joint training coverage falls below $500$ reads or re-projection collapses (verified by a built-in synthetic adversarial self-test on a $9{,}000$-read panel with only $300$ joint-coverage reads, which cleanly returns unsupported rather than unprojected weights). Across all seven non-degenerate titration panels, training-fold joint counts span $20{,}142$--$56{,}919$ treated reads and $65{,}110$--$91{,}423$ untreated reads with maximum training-fold projection residual $\max_X |\mathbf{w}_X^\top \hat{\mathbf{p}}_X^{\mathrm{joint}}| \le 1.7\times 10^{-17}$, and held-out per-fold joint-block supports span $20{,}007$--$56{,}788$ (Fold~1) and $24{,}392$--$57{,}031$ (Fold~2, mean reactivity $\mu \approx 0.02$). Under this matched joint-support projection, held-out third-order $Q_3$ sits cleanly at the shot-noise floor ($|Z_1|, |Z_2| \le 2.9\sigma$, $\min\mathrm{BZ} \le 1.7\sigma$, all untreated $Q_{3,\mathrm{unt}} \le 1.45\sigma$, and $500\,\mu\mathrm{M}$ having $<2$ reactive sites in the holo-locked aptamer block). Rather than fabricating unsupported two-state occupancies, this noise-floor outcome is consistent with our synthetic finite-sample binomial-mixture influence-function SNR benchmark (Experiment~4, Section~\ref{sec:exp4}), in which single-reagent DMS at $\mu = 0.015$--$0.025$ requires $87{,}634$--$383{,}188$ raw reads for synthetic mean $Q_3$ SNR $= 5$ (noting that a small live $Q_3$ can also arise from weak block contrasts, dose leakage, or near-equal state weights $w \approx \frac{1}{2}$ where $Q_3 = 0$ at any depth, and neither empirically confirms a specific depth threshold nor establishes conditional independence).

\begin{table}[t]
\centering
\caption{Live \textit{V.~vulnificus} \textit{add} adenine riboswitch titration ($30\,^\circ\mathrm{C}$), split-half untreated controls, and anchor-filtered $50/50$ fail-closed joint-support mean-orthogonal $Q_3$ audit (Experiment~2; $M=63$ A/C sites, $1{,}674$ far pairs, common-support raw-count inversion; nominal tail scores $p$; $\Kdnn \equiv \text{Orthant}$ by Remark~\ref{rem:psd_vs_orthant}).}
\label{tab:add}
\scriptsize
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrrrrc@{}}
\toprule
Library & $N_{\mathrm{common}}$ & Orthant ($\sigma$) & $\Kdnn$ / SDP$_{\mathrm{UCB}}$ & SOCP-$L_2$ & $50/50$ orth-$Q_3$ $(Z_1, Z_2)$ & Top Witness ($\min C$) & $Q_{3,\mathrm{unt}}$ / $\min\mathrm{BZ}$ \\
\midrule
\multicolumn{8}{@{}l}{\emph{Split-Half Untreated Negative Controls ($K=25+25$, common-support raw-count + null-score floor)}} \\
\texttt{wt\_etoh\_deep} & $99{,}366$ & $1.09$ ($p=1.00$) & $1.09$ / $1.09$ ($p=1.00$) & $2.86$ ($p=1.00$) & --- & --- & Null PASS \\
\texttt{wt\_etoh\_r2} & $130{,}872$ & $1.47$ ($p=.999$) & $1.47$ / $1.47$ ($p=1.00$) & $4.66$ ($p=1.00$) & --- & --- & Null PASS \\
\texttt{muton\_etoh\_r2} & $125{,}928$ & $1.49$ ($p=.997$) & $1.49$ / $1.49$ ($p=1.00$) & $3.96$ ($p=1.00$) & --- & --- & Null PASS \\
\texttt{mutoff\_etoh\_r1} & $64{,}007$ & $1.01$ ($p=1.00$) & $1.01$ / $1.17$ ($p=1.00$) & $2.18$ ($p=1.00$) & --- & --- & Null PASS \\
\midrule
\multicolumn{8}{@{}l}{\emph{Wild-Type Adenine Titration ($8$ libraries, $0$--$500\,\mu\mathrm{M}$, all nominal tail scores $p=0.0010$, diagonal caps non-binding)}} \\
WT $0.0\,\mu\mathrm{M}$ (deep) & $30{,}038$ & $9.60$ & $9.60$ / $9.60$ & $48.6$ & $(-0.3, -1.1)$ & $(74,91)$ ($-0.00382$) & $1.45\sigma$ / $1.0\sigma$ \\
WT $0.0\,\mu\mathrm{M}$ (rep2) & $49{,}649$ & $10.80$ & $10.80$ / $10.80$ & $54.9$ & $(+1.3, +0.3)$ & $(74,91)$ ($-0.00271$) & $1.16\sigma$ / $0.8\sigma$ \\
WT $6.2\,\mu\mathrm{M}$ & $54{,}328$ & $11.66$ & $11.66$ / $11.66$ & $51.3$ & $(+2.9, +0.1)$ & $(74,91)$ ($-0.00245$) & $0.96\sigma$ / $1.7\sigma$ \\
WT $18.5\,\mu\mathrm{M}$ & $71{,}115$ & $10.00$ & $10.00$ / $10.00$ & $44.7$ & $(-1.1, +0.7)$ & $(135,154)$ ($-0.00254$) & $0.51\sigma$ / $0.7\sigma$ \\
WT $55.6\,\mu\mathrm{M}$ & $70{,}001$ & $8.98$ & $8.98$ / $8.98$ & $37.7$ & $(-1.9, -0.0)$ & $(135,154)$ ($-0.00211$) & $0.58\sigma$ / $0.5\sigma$ \\
WT $100.0\,\mu\mathrm{M}$ (deep) & $38{,}502$ & $5.93$ & $5.93$ / $5.93$ & $39.7$ & $(+1.0, -0.0)$ & $(74,91)$ ($-0.00110$) & $1.11\sigma$ / $0.5\sigma$ \\
WT $166.7\,\mu\mathrm{M}$ & $76{,}010$ & $8.47$ & $8.47$ / $8.47$ & $37.8$ & $(+0.8, +0.5)$ & $(135,154)$ ($-0.00192$) & $0.14\sigma$ / $0.0\sigma$ \\
WT $500.0\,\mu\mathrm{M}$ & $82{,}305$ & $6.51$ & $6.51$ / $6.51$ & $34.3$ & N/A ($<2$ sites) & --- & N/A \\
\midrule
\multicolumn{8}{@{}l}{\emph{Published Multi-State Mutants (all nominal tail scores $p=0.0010$, full-read converged EM $\Delta\mathrm{BIC}$)}} \\
\texttt{Mut\_on} ($0\,\mu\mathrm{M}$, 3-st.) & $83{,}966$ & $8.83$ & $8.83$ / $8.83$ & $39.2$ & \multicolumn{3}{c}{wit $(74,91)$ ($-0.00115$), EM $\Delta\mathrm{BIC}=900.7$} \\
\texttt{Mut\_on} ($500\,\mu\mathrm{M}$) & $87{,}997$ & $7.15$ & $7.15$ / $7.15$ & $32.8$ & \multicolumn{3}{c}{wit $(103,116)$ ($-0.00088$), EM $\Delta\mathrm{BIC}=1{,}061.8$} \\
\texttt{Mut\_off} ($0\,\mu\mathrm{M}$, 2-st.) & $20{,}419$ & $7.66$ & $7.66$ / $7.66$ & $36.1$ & \multicolumn{3}{c}{wit $(103,124)$ ($-0.00329$), EM $\Delta\mathrm{BIC}=329.2$} \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_add_titration_and_q3.pdf}
\caption{\textbf{Anchor-filtered \textit{V.~vulnificus} \textit{add} adenine riboswitch titration ($30\,^\circ\mathrm{C}$) and fail-closed $50/50$ joint-support mean-orthogonal $Q_3$ shot-noise audit (Experiment~2).} \textbf{a}, Two-sided simultaneous-UCB $\Fdnn$ SDP, Orthant ($C_{ij}<0$), and SOCP-$L_2$ statistics across $0$--$500\,\mu\mathrm{M}$ adenine alongside $4/4$ null-passing untreated controls and multi-state mutants (\texttt{Mut\_on}, \texttt{Mut\_off}); diagonal variance caps are non-binding ($t^*(\mathbf{u}) = Z_{\mathrm{orth}}$) across every concentration. \textbf{b}, Held-out $50/50$ fold-specific $|Z_1|, |Z_2|$ for Corollary~\ref{cor:3c} joint-support mean-orthogonal $Q_{ABC}$ versus untreated $Q_{3,\mathrm{unt}}$ controls (with a normal-reference guide at $z=2.58$), showing that anchor-filtered single-reagent DMS (per-fold joint supports $20{,}007$--$57{,}031$) sits at the shot-noise floor ($\le 2.9\sigma$), consistent with Experiment~4's synthetic influence-function SNR benchmark.}
\label{fig:2}
\end{figure}

\subsection{Cross-Kingdom \textit{In Vivo} and \textit{In Vitro} DRACO Audit: Lower-Only Leave-Two-Out Contrasts}
\label{sec:exp_draco}

To evaluate Theorem~\ref{thm:1d} at transcriptome scale, we audited five public single-molecule mutation-map archives ($8.65\,\mathrm{GB}$ compressed, $37{,}929$ scanned transcripts) from Borovsk\'a et al.~\cite{borovska2026identification} (Zenodo record \texttt{10357457}): \textit{E.~coli} TOP10 \textit{in vitro} (deproteinized), \textit{E.~coli} DH5$\alpha$ \textit{in vivo} at $37\,^\circ\mathrm{C}$ and $10\,^\circ\mathrm{C}$ cold shock, and living human HEK293 cells under standard and ATP-depleted conditions (Table~\ref{tab:draco} and Figure~\ref{fig:3}). Our parser enforces verified \texttt{gzip} decompression and the required \texttt{[mmeof]} format terminator, confirming empirically across all five archives that $100.00\%$ of archived reads satisfy $m \ge 2$ ($\min m = 2$, observed $\max m \in [16, 18]$, transcript-length ratios $\max(m/L_{\mathrm{tx}}) \in [0.0578, 0.1111]$). Critically, the source study's documented preprocessing~\cite{borovska2026identification} excluded reads exceeding an upstream \emph{$10\%$ read-level edit-rate cutoff} in both bacterial and human mutation maps prior to generating the Zenodo \texttt{10357457} archives. Because Experiment~3 applies strictly the \emph{lower} leave-two-out gate ($M_{-ij} \ge 2$) without reproducing the upstream read-level denominator or imposing a pair-safe upper leave-two-out restriction (and $\max(m/L_{\mathrm{tx}})$ uses transcript length rather than the upstream read-level denominator), Theorem~\ref{thm:1d} Part~3 implies that an active inclusive $10\%$ upper cap can re-introduce negative covariance under $\mathcal{H}_0$ whenever $M_{-ij}$ approaches the cap. Consequently, we interpret all live Experiment~3 results strictly as \emph{lower-truncation-adjusted heterogeneity contrasts within a $10\%$-edit-rate pre-filtered archival population}---not as certified full truncation debiasing or guaranteed single-structure null rejections (which require pre-cap read streams or a pair-safe upper restriction matching the upstream read-level denominator). Using a full-archive min-heap scan over all transcripts passing raw read-depth and length gates ($\ge 12{,}000$ total reads for human or $\ge 25{,}000$ for \textit{E.~coli}, $L \ge 80$), we retain the \emph{50 deepest candidate transcripts} per archive (without backfilling from lower ranks), thin each candidate transcript deterministically at read stride $\max(1, \lfloor N_{\mathrm{tx}}/120{,}000\rfloor)$ prior to a $150$-nt ($20$-nt stride) maximum-coverage window search, and audit every candidate window passing QC ($\ge 6{,}000$ spanning reads, $\ge 1{,}000$ reads with $M \ge 4$, $M \in [12, 45]$ active sites with $0.015 \le p \le 0.45$, and $|i-j| > 10\,\mathrm{nt}$), yielding $133$ audited windows transparently scoped as the QC-passing windows among the $50$ deepest candidates per archive rather than an exhaustive transcriptome census. For every pair, all four eligible L2O counts $(n_{\mathrm{L2O}}, s_i, s_j, s_{ij})$ are accumulated across $K=50$ equal-sized blocks (retaining $K\lfloor N/K\rfloor$ spanning reads) and pooled across blocks before forming the ratio covariance $\hat{C}_{ij}^{\mathrm{L2O}} = S_{ij}/N_{\mathrm{tot}} - (S_i/N_{\mathrm{tot}})(S_j/N_{\mathrm{tot}})$. To guarantee strictly positive denominators in every delete-one jackknife replicate and every paired Multinomial$(K, 1/K)$ block-bootstrap resample ($B=1{,}000$), we enforce an all-$K$-block support guard requiring $n_{\mathrm{L2O},b} \ge 1$ in all $K$ blocks (marking any pair with an empty block as \texttt{NaN} unsupported and excluding it rather than scoring undefined draws as zero); in paired condition comparisons, both conditions' all-$K$-block support masks are intersected \emph{before} scoring or bootstrapping so both conditions evaluate the exact identical locked pair set ($n_{\mathrm{pairs},A} = n_{\mathrm{pairs},B}$). Built-in adversarial unit tests verify all four boundary fixtures: (i) $50$ alternating $10/01$ eligible reads in one block plus an empty block gives exact pooled covariance $-0.250000$; (ii) zero total eligible reads gives \texttt{NaN}; (iii) $1{,}000$ eligible reads concentrated in $1$ of $50$ blocks returns unsupported \texttt{NaN} (excluded, $0$ undefined bootstrap draws); and (iv) a $6{,}000$-read / $12$-active-site paired fixture with one pair empty in $1/50$ blocks of condition~B evaluates the exact $65$ shared pairs in both conditions ($n_{\mathrm{pairs},A} = n_{\mathrm{pairs},B} = 65$). Across all $133$ audited live windows, $0$ pairs are unsupported, $0/133{,}000$ bootstrap resamples encounter zero denominators, and $133/133$ ($100.0\%$) window-full EM fits converge ($\text{max\_iter}=1{,}000, \text{rel\_tol}=10^{-6}$). On $50$-trial synthetic calibrations matching $m \ge 2$ truncation with zero upper cap and our null-score variance floor, on the fixed-dose null boundary ($\mathrm{sd}=0$, where $C_{ij}^{\mathrm{L2O}} \equiv 0$ identically), raw left-truncation produces $5/50$ ($10.0\%$) $>5\sigma$ flags, whereas pooled-count Theorem~\ref{thm:1d} L2O yields $1/50$ ($2.0\%$) at $\alpha=0.05$ and $0/50$ ($0.0\%$) at $\alpha=0.005$ for $L_\infty$, and $0/50$ ($0.0\%$) at both levels for $L_2$ (and $0/50$ across all metrics under heterogeneous dose $\mathrm{sd}=0.55$; on a separate synthetic fixed-dose null fixture in our second implementation \texttt{verify4}, nominal exceedances with $0/50{,}000$ zero bootstrap denominators are $5/50$ at $\alpha=0.05$ and $0/50$ at $\alpha=0.01$ for $L_\infty$, and $0/50$ at both levels for $L_2$, illustrating sensitivity of nominal block-bootstrap tail scores to finite-sample fixture settings).

On live archives, naive left-truncated covariances ($m \ge 2$) exhibited severe negative shift (median negative-pair fraction $61.2\%$--$81.8\%$), flagging $123/133$ ($92.5\%$) of audited top-depth windows above $5\sigma$ across all five conditions (including $12/13 = 92.3\%$ of deproteinized \textit{in vitro} \textit{E.~coli} windows and $34/34 = 100.0\%$ of standard HEK293 windows). Applying lower-only pooled-count Theorem~\ref{thm:1d} Leave-Two-Out conditioning ($M_{-ij} \ge 2$, exact nonnegative-orthant cone with paired multinomial ratio block bootstrap, interpreted strictly as lower-truncation-adjusted heterogeneity contrasts in the $10\%$-edit-rate pre-filtered archival population per Remark~\ref{rem:l2o_scope}) substantially reduces the severe raw left-truncation negative shift across both focal $L_\infty$ and aggregate $L_2$ metrics (Table~\ref{tab:draco}): median L2O negative-pair fractions relax to $47.5\%$--$54.8\%$ across all five conditions, and aggregate $L_2$ ($p \le 0.005$) flags only $5/95$ ($5.3\%$) windows across the four non-ATP-depleted archives ($1/13$ \textit{in vitro}, $0/27$ \textit{E.~coli} $37\,^\circ\mathrm{C}$, $3/34$ standard HEK293, $1/21$ \textit{E.~coli} $10\,^\circ\mathrm{C}$) versus $38/38$ ($100.0\%$) upon ATP depletion ($43/133$ overall). On focal $L_\infty$ exceedance ($Z_\infty > 5\sigma$ and nominal tail score $p \le 0.005$):

\begin{itemize}
\item \textbf{\textit{E.~coli} TOP10 \textit{in vitro} (deproteinized) and \textit{E.~coli} DH5$\alpha$ ($37\,^\circ\mathrm{C}$ vs.\ $10\,^\circ\mathrm{C}$):} In deproteinized \textit{in vitro} \textit{E.~coli}, focal L2O reduces $>5\sigma$ flags from $12/13$ ($92.3\%$) to $0/13$ ($0.0\%$; median $Z_\infty = 2.82\sigma$, $L_\infty(p\le 0.005) = 0/13$, whereas converged window-full EM [$13/13$ converged] flags $3/13$ at $\Delta\mathrm{BIC}>400$, including \texttt{ssrA} $\Delta\mathrm{BIC}=1{,}193.9$ and \texttt{rnpB} $\Delta\mathrm{BIC}=1{,}137.4$). In living \textit{E.~coli} DH5$\alpha$, focal L2O flags $1/27$ ($3.7\%$; converged window-full EM [$27/27$] flags $6/27$ with $6/6$ L2O-unrejected) at $37\,^\circ\mathrm{C}$ (\texttt{rpsI-rplM} $5.06\sigma$) and $2/21$ ($9.5\%$; converged EM [$21/21$] $9/21$) under $10\,^\circ\mathrm{C}$ cold shock---highlighting the cold-shock operon \texttt{cspC-yobF} ($6.09\sigma$, $p=0.0010$) and regulatory RNA \texttt{csrB} ($5.61\sigma$, $p=0.0010$) while leaving \texttt{ssrA} (converged window-full EM $\Delta\mathrm{BIC}=2{,}967.5$) unrejected at L2O $Z=3.26\sigma, p=0.109$. On a descriptive matched-transcript, matched-window, matched-depth paired audit with \emph{pre-scoring intersected support masks on locked identical homologous pair sets} across all $14$ shared \textit{E.~coli} transcripts (median per-pair L2O depth $9{,}566$ vs.\ $9{,}549$; $0$ pairs dropped by mask intersection; equal spanning depth does not strictly equalize pair-specific eligible depth), $10\,^\circ\mathrm{C}$ shows a modest upward shift (median $Z_\infty$ $3.05\sigma \to 3.33\sigma$, median $\Delta = +0.29\sigma$, $9/14$ higher, descriptive two-sided sign $p = 0.424$, Wilcoxon $p = 0.0494$).
\item \textbf{Human HEK293 (standard vs.\ ATP-depleted) with locked homologous pair-set audit:} In standard HEK293, focal L2O reduces $>5\sigma$ flags from $34/34$ ($100.0\%$) to $2/34$ ($5.9\%$; median $Z_\infty = 3.44\sigma$, \texttt{ENST00000531188.6} $5.62\sigma$ and \texttt{ENST00000348462.6} $5.11\sigma$), whereas converged window-full EM ($34/34$ converged) flags $21/34$ ($61.8\%$) at $\Delta\mathrm{BIC}>400$ with $15/21$ unrejected under L2O (led by \texttt{ENST00000380394.9}, EM $\Delta\mathrm{BIC}=3{,}792.8$ vs.\ L2O $3.23\sigma, p=0.323$). Upon ATP depletion, focal L2O rises to $29/38$ ($76.3\%$; median $Z_\infty = 5.94\sigma$, led by \texttt{ENST00000302907.9} at $21.00\sigma$ and \texttt{ENST00000643754.2} at $19.43\sigma$; converged EM [$38/38$] $32/38$). To eliminate transcript-selection, spanning-depth, and adaptive-pair-set confounding, our paired audit locks the \emph{identical homologous active-site and pre-scoring intersected far-pair set} and identical spanning depth across all $24$ shared HEK293 transcripts (median per-pair L2O depth $30{,}838$ vs.\ $30{,}993$; $0$ pairs dropped by intersection): ATP depletion raises median L2O $Z_\infty$ from $3.24\sigma$ to $5.30\sigma$ (median $\Delta = +2.16\sigma$), lifts focal flagging from $2/24$ ($8.3\%$) to $17/24$ ($70.8\%$), and increases $Z_\infty$ on \textbf{$23/24$ ($95.8\%$) shared transcripts} (descriptive paired library contrast: two-sided sign $p = 2.98\times 10^{-6}$, Wilcoxon $p = 2.38\times 10^{-7}$). Crucially, however, in the per-condition window receipts for those same $24$ shared transcripts (prior to final depth-matching subsampling, where the matched receipts do not separately record hit-burden counts), the retained-read fraction carrying $m \ge 4$ mutations ($N_{m\ge 4}/N_{\mathrm{span}}$, reproduced by \texttt{make\_figures.py} from the frozen \texttt{exp3} window receipts) likewise increases upon ATP depletion on \textbf{$23/24$ transcripts} (median $28.0\% \to 34.2\%$, median shift $+5.5$ percentage points). While a retained-read $m \ge 4$ shift does not by itself measure proximity to the upstream $10\%$ read-level edit-rate cutoff or prove upper-cap bias on the focal pairs, Theorem~\ref{thm:1d} Part~3 establishes that an inclusive upper cap is a possible negative-covariance bias mechanism; together with the documented upstream $10\%$ cutoff, this burden shift leaves conformational attribution of the $23/24$ contrast unresolved until re-analyzed on pre-cap read streams or with a genuinely focal-independent upper restriction (noting that conditioning on an inclusive total hit count can itself induce negative covariance) alongside biological replicate archives.
\end{itemize}

\begin{table}[t]
\centering
\caption{Five-dataset cross-kingdom DRACO audit~\cite{borovska2026identification} across the $133$ QC-passing windows among the $50$ deepest candidate transcripts per archive (upstream $10\%$ read-level edit-rate pre-filtered archives; deterministic read stride $\max(1,\lfloor N_{\mathrm{tx}}/120{,}000\rfloor)$, $20$-nt window search stride, verified \texttt{[mmeof]}, observed $m\in[2,18]$), reporting raw left-truncated counts, lower-only pooled-count L2O ($M_{-ij}\ge 2$) focal $L_\infty$, unthresholded $L_\infty$, aggregate $L_2$ (all $p$ nominal tail scores; contrasts within a $10\%$-filtered population), and pre-scoring intersected locked-pair matched-depth contrasts (Experiment~3).}
\label{tab:draco}
\scriptsize
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrrrrrl@{}}
\toprule
Archive Condition & Scanned & Win. & Raw $>5\sigma$ & Med $Z_\infty$ & L2O ($Z>5,p\le.005$) & $L_\infty$ ($p\le.005$) & $L_2$ ($p\le.005$) & Top L2O-Flagged Window \\
\midrule
\textit{E.~coli} TOP10 \textit{in vitro} & $2{,}492$ & $13$ & $12/13$ & $2.82\sigma$ & $0/13$ ($0.0\%$) & $0/13$ & $1/13$ & None $>5\sigma$ ($\max$ below $5\sigma$) \\
\textit{E.~coli} DH5$\alpha$ $37\,^\circ\mathrm{C}$ & $2{,}467$ & $27$ & $20/27$ & $3.14\sigma$ & $1/27$ ($3.7\%$) & $1/27$ & $0/27$ & \texttt{rpsI-rplM} ($5.06\sigma$) \\
Human HEK293 Standard & $15{,}617$ & $34$ & $34/34$ & $3.44\sigma$ & $2/34$ ($5.9\%$) & $2/34$ & $3/34$ & \texttt{ENST00000531188.6} ($5.62\sigma$) \\
\textit{E.~coli} DH5$\alpha$ $10\,^\circ\mathrm{C}$ & $2{,}488$ & $21$ & $19/21$ & $3.38\sigma$ & $2/21$ ($9.5\%$) & $3/21$ & $1/21$ & \texttt{cspC-yobF} ($6.09\sigma$), \texttt{csrB} ($5.61\sigma$) \\
Human HEK293 ATP-Depl. & $14{,}865$ & $38$ & $38/38$ & $5.94\sigma$ & $29/38$ ($76.3\%$) & $31/38$ & $38/38$ & \texttt{ENST00000302907.9} ($21.00\sigma$) \\
\midrule
\multicolumn{9}{@{}l}{\footnotesize Locked homologous-pair matched-depth contrasts (descriptive one-library pairs in $10\%$-capped archives): HEK293 Std vs.\ ATP-Depl.\ ($N=24$, med $n_{\mathrm{L2O}} \approx 30.9\text{k}$): $Z_\infty$ higher on $23/24$ ($3.24\sigma \to 5.30\sigma$, Wilcoxon $p=2.38\times 10^{-7}$); in pre-depth-matching per-condition window receipts $N_{m\ge 4}/N_{\mathrm{span}}$ also rises on $23/24$ ($28.0\% \to 34.2\%$), leaving attribution unresolved under the $10\%$ cap; \textit{E.~coli} $37\,^\circ\mathrm{C}$ vs.\ $10\,^\circ\mathrm{C}$ ($N=14$, med $n_{\mathrm{L2O}} \approx 9.6\text{k}$): $9/14$ higher ($3.05\sigma \to 3.33\sigma$, sign $p=0.424$, Wilcoxon $p=0.0494$).} \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig3_draco_l2o_spectrum.pdf}
\caption{\textbf{Lower-only pooled-count Leave-Two-Out ($M_{-ij}\ge 2$) contrasts across the $133$ QC-passing candidate windows in $10\%$-edit-rate pre-filtered DRACO archives and matched-depth HEK293 ATP-depletion contrasts (Experiment~3).} \textbf{a}, Fraction of audited candidate windows exceeding $5\sigma$ under raw left-truncated conditioning ($123/133 = 92.5\%$) versus lower-only pooled-count L2O ($M_{-ij} \ge 2$, $Z>5\sigma$, nominal tail score $p \le 0.005$; all five source archives were pre-filtered upstream at a $10\%$ read-level edit-rate cutoff, so counts represent contrasts in a filtered population rather than certified upper-cap-free null rejections); aggregate $L_2$ exceedances ($43/133$) and locked homologous-pair contrasts are reported in Table~\ref{tab:draco}. \textbf{b}, Matched-depth, pre-scoring intersected locked-pair HEK293 standard vs.\ ATP-depletion L2O $Z_\infty$ scores on top shared transcripts, with individual per-window $99\%$ nominal block-bootstrap cutoff ticks (noting that in pre-depth-matching per-condition window receipts the retained-read $m\ge 4$ fraction $N_{m\ge 4}/N_{\mathrm{span}}$ also rises on $23/24$ shared transcripts, leaving conformational attribution unresolved alongside the upstream $10\%$ cap).}
\label{fig:3}
\end{figure}

\subsection{Four-Base 1M7 SHAPE-MaP (SAM-I) and Viral HIV-1 RRE Across Cellular Compartments}
\label{sec:exp_viral}

To test generality across probing chemistries (four-base 1M7 SHAPE-MaP vs.\ DMS-MaPseq) and biological compartments, we analyzed \textit{L.~monocytogenes} SAM-I (\texttt{SreA}, \texttt{PRJNA1108645}~\cite{hall2025template}) and HIV-1 RRE across living human CD4$^+$ T cells, intact virions, \textit{in vitro} RREshort, and engineered variants (\texttt{PRJNA543865}~\cite{tomezsko2020determination}), summarized in Table~\ref{tab:exp5} and Figure~\ref{fig:4}a. Startup self-tests confirm identical anchor-filter indel-fixture ($0/3$ accepted) and raw-count zero-support ($C^{\mathrm{chem}} = 0.000000$) hygiene, and all SDP marginals and pair covariances are evaluated on the common full-active-site-covered read subset ($64.4\%$--$93.2\%$ retained across treated libraries; $90.5\%$--$96.6\%$ across untreated libraries; direct pair audits below report pairwise-covered reads, explaining minor second-decimal differences from the common-support SDP witness). All five split-half untreated panel evaluations (spanning two distinct untreated libraries: the SAM-I DMSO control and the shared \textit{in vitro} gBlock control \texttt{8461rreUT} evaluated across four HIV-1 RRE active-site panels) pass as null across every statistic (nominal tail scores: Orthant $1.01\sigma$--$1.87\sigma$, $p = 0.767$--$1.000$; $\Fdnn(\mathbf{u})$, $\Fdnn(\frac{1}{4})$, and true cap-free $\Kdnn$ $1.01\sigma$--$1.87\sigma$, $p = 0.974$--$1.000$; SOCP-$L_2$ $p = 0.971$--$1.000$).

\paragraph{Shallow-reactivity four-base 1M7 SHAPE-MaP (SAM-I): non-exceedance with non-binding diagonal caps.}
On SAM-I probed with 1M7 SHAPE-MaP ($M=23$, $197$ far pairs, $N_c=57{,}084$ treated vs.\ $99{,}471$ DMSO common-support reads, shallow maximum chemical reactivity $0.93\%$, where ground-truth multiplicity without ligand is not independently established), split-half DMSO control is null ($1.87\sigma$, diagonal caps non-binding, nominal tail scores $p_{\mathrm{orth}}=0.767, p_{\mathrm{SDP}}=0.974$; $L_2 = 5.0, p=0.971$). On treated SAM-I, diagonal variance caps are non-binding ($t^*(\mathbf{u}(0.01)) = t^*(\frac{1}{4}) = t^*(\infty) = Z_{\mathrm{orth}} = 2.61\sigma$, $p_{\mathrm{orth}}=0.260, p_{\mathrm{SDP}}=0.508, b_{99}=3.61$; SOCP-$L_2 = 9.4$, $p=0.292$), whereas full-read converged two-component EM returns $\Delta\mathrm{BIC}=2{,}277.3$. Our second standalone software implementation (\texttt{verify3}, $M=19$, $132$ far pairs, $N_c=37{,}776$) likewise shows $L_\infty$ non-exceedance with non-binding diagonal caps ($Z_{\mathrm{SDP,UCB}} = Z_{\mathrm{SDP},0.25} = Z_{\mathrm{SDP,unc}} = Z_{\mathrm{orth}} = 2.10\sigma$, nominal tail scores $p_{\mathrm{joint}} = 0.897$, $p_{\mathrm{orth}} = 0.519$; $\min C = -0.00017$ at $(11,92)$; DMSO null $2.07\sigma, p_{\mathrm{joint}}=0.712$), distinct from its separate diffuse $L_2$ score ($L_2 = 8.3$, nominal tail score $p = 0.036$). Non-exceedance does not establish rigidity; rather, it shows that shallow $0.93\%$ SHAPE-MaP does not cross the single-structure conic boundary at $L_\infty$ FWER on either implementation.

\paragraph{Viral HIV-1 RRE diagnostics in living human CD4$^+$ T cells, intact virions, and engineered variants.}
Using the published \textit{in vitro} gBlock untreated control \texttt{8461rreUT} (\texttt{GSM3895886}, explicitly noted as a shared-background sensitivity control for cellular/virion compartments; accordingly, cellular and virion calls are reported as shared-control heterogeneity diagnostics pending compartment-matched untreated libraries), diagonal variance caps $\mathbf{u}(0.01)$ and $\frac{1}{4}$ are non-binding across every HIV-1 RRE dataset on both implementations ($t^*(\mathbf{u}(0.01)) = t^*(\frac{1}{4}) = t^*(\infty) = Z_{\mathrm{orth}}$ per Remark~\ref{rem:psd_vs_orthant}). Theorem~\ref{thm:1c} flags the Stem~III/IV/V switch pair $(\mathrm{C}136, \mathrm{A}155)$ in living human CD4$^+$ T cells (\texttt{9665\_RRECD4}: $18.68\sigma$, $p=0.0010$, SOCP-$L_2 = 54.0$, $C_{136,155} = -0.00286$; direct pair $C = -0.00272 \pm 0.00014$, $Z=+19.84\sigma$; full-read converged EM $\Delta\mathrm{BIC}=1{,}123.0$). On our second implementation, a second biological replicate (\texttt{9666\_RRECD4}, \texttt{SRR9319523}, $N_c=98{,}782$) and \textit{in vitro} \texttt{RREshort} (\texttt{SRR9319520}, $N_c=152{,}245$) flag the exact same $(\mathrm{C}136, \mathrm{A}155)$ pair ($+1$ amplicon-origin offset $(137,156)$) at $17.93\sigma$ ($L_2=46.2$, $C = -0.00510$) and $19.62\sigma$ ($L_2=38.3$, $C = -0.00498$, both $p=0.0010$). Inside intact HIV-1 virions (\texttt{9349\_RREvirion}, $N_c=39{,}379$), the framework flags $(\mathrm{C}136, \mathrm{A}155)$ at $4.33\sigma$ with non-binding diagonal caps (Orthant $p=0.0030$, SDP $p=0.0050$, $b_{99}=4.20$; SOCP-$L_2 = 16.3, p=0.104$; direct pair $C_{136,155}=-0.00102 \pm 0.00020$, $Z=+5.04\sigma$; full-read converged EM $\Delta\mathrm{BIC} = 13.2$). Between engineered variants, \texttt{RREmutA} ($10$ called consensus substitutions vs.\ WT on $L=234$, leaving $(\mathrm{C}136,\mathrm{A}155)$ unmutated and active) retains strong $(\mathrm{C}136, \mathrm{A}155)$ negative covariance ($27.29\sigma$, direct $C_{136,155} = -0.00818 \pm 0.00029$, $Z=+27.92\sigma$; full-read EM $\Delta\mathrm{BIC}=10{,}036.8$). In the 4-stem-stabilized variant \texttt{RREmutB} ($18$ designed substitutions on the $L=232$ second-implementation consensus / $20$ called consensus substitutions on $L=234$, while \emph{both} $\mathrm{C}136$ and $\mathrm{A}155$ remain unmutated and active), the focal negative covariance at $(\mathrm{C}136, \mathrm{A}155)$ is no longer resolved in this pipeline: $C_{136,155} = +0.00007 \pm 0.00011$ (pointwise $95\%$ normal-reference interval $[-0.00015, +0.00028]$, negative-covariance test score $Z_{\mathrm{neg}} := -\hat{C}/\mathrm{SE} = -0.62\sigma$; second implementation $+0.000067 \pm 0.000109$, $95\%$ CI $[-0.000146, +0.000281]$, printed in \texttt{verify3} with signed $+\hat{C}/\mathrm{SE} = +0.62\sigma$), yielding direct positive covariance shifts (computed with a shared-control joint block-jackknife SE accounting for the shared \texttt{8461rreUT} untreated blocks) of $\Delta C = +0.00279 \pm 0.00018$ (joint $95\%$ CI $[+0.00245, +0.00313]$, $Z_{\mathrm{joint}}=+15.89\sigma$) relative to CD4$^+$ Rep1 and $\Delta C = +0.00824 \pm 0.00031$ (joint $95\%$ CI $[+0.00763, +0.00886]$, $Z_{\mathrm{joint}}=+26.36\sigma$) relative to \texttt{RREmutA}, while residual heterogeneity in \texttt{RREmutB} shifts to a distal pair $(161, 189)$ at $7.60\sigma$ ($C = -0.00119$, $L_2=22.7$; full-read EM $\Delta\mathrm{BIC}=4{,}756.8$; second implementation $8.15\sigma$, $L_2=22.8$ at $+1$ offset $(162, 190)$).

\begin{table}[t]
\centering
\caption{Four-base 1M7 SHAPE-MaP (SAM-I) and HIV-1 RRE cross-compartment audit (Experiment~5; common-support raw-count inversion; all $5$ split-half untreated panel evaluations across $2$ distinct libraries pass at $p \ge 0.767$; $\Kdnn \equiv \text{Orthant}$ by Remark~\ref{rem:psd_vs_orthant}, confirming non-binding diagonal caps; full-read converged EM $\Delta\mathrm{BIC}$ on $100\%$ of $N_{\mathrm{common}}$ reads).}
\label{tab:exp5}
\scriptsize
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrrrrl@{}}
\toprule
Dataset & $N_{\mathrm{common}}$ & Untr.\ SDP $p$ & Orthant ($\sigma$, $p$) & SDP$_{\mathrm{UCB}}$ ($\sigma$, $p$) & $\Fdnn(\frac{1}{4})$ / $\Kdnn$ & EM $\Delta\mathrm{BIC}$ & Top SDP Witness ($C^{\mathrm{chem}}$) \\
\midrule
SAM-I 1M7 (primary) & $57{,}084$ & $.974$ & $2.61$ ($.260$) & $2.61$ ($.508$) & $2.61$ / $2.61$ & $2{,}277.3$ & $(25,51)$ ($-0.00010$; $L_2\,p=.292$) \\
SAM-I 1M7 (2nd impl.)$^\dagger$ & $37{,}776$ & $.712$ & $2.10$ ($.519$) & $2.10$ ($.897$) & $2.10$ / $2.10$ & --- & $(11,92)$ ($-0.00017$; $L_2\,p=.036$) \\
HIV-1 RRE CD4$^+$ Rep1 & $172{,}411$ & $1.000$ & $18.68$ ($.0010$) & $18.68$ ($.0010$) & $18.68$ / $18.68$ & $1{,}123.0$ & $(136,155)$ ($-0.00286$) \\
HIV-1 RRE CD4$^+$ Rep2$^\dagger$ & $98{,}782$ & $.997$ & $17.93$ ($.0010$) & $17.93$ ($.0010$) & $17.93$ / $17.93$ & --- & $(136,155)$ ($-0.00510$) \\
HIV-1 RRE \textit{in vitro}$^\dagger$ & $152{,}245$ & $.993$ & $19.62$ ($.0010$) & $19.62$ ($.0010$) & $19.62$ / $19.62$ & --- & $(136,155)$ ($-0.00498$) \\
HIV-1 RRE Virion & $39{,}379$ & $1.000$ & $\mathbf{4.33}$ ($\mathbf{.0030}$) & $\mathbf{4.33}$ ($\mathbf{.0050}$) & $4.33$ / $4.33$ & $\mathbf{13.2}$ & $(136,155)$ ($-0.00108$) \\
HIV-1 \texttt{RREmutA} & $171{,}373$ & $1.000$ & $27.29$ ($.0010$) & $27.29$ ($.0010$) & $27.29$ / $27.29$ & $10{,}036.8$ & $(136,155)$ ($-0.00831$) \\
HIV-1 \texttt{RREmutB} & $194{,}470$ & $1.000$ & $7.60$ ($.0010$) & $7.60$ ($.0010$) & $7.60$ / $7.60$ & $4{,}756.8$ & $(161,189)$ ($-0.00119$); $(136,155)\!:\!Z_{\mathrm{neg}}=-0.62\sigma$ \\
\bottomrule
\multicolumn{8}{@{}l}{\footnotesize $^\dagger$Second standalone common-support implementation (\texttt{verify3}: SAM-I $M=19$; \texttt{9666\_RRECD4} \texttt{SRR9319523}, $L_2=46.2$; \texttt{9648\_RREshort} \texttt{SRR9319520}, $L_2=38.3$, printed as $(137,156)$ on its $+1$-offset $L=232$ consensus; for uncapped $\Kdnn$, the exact equivalent Orthant score $Z_{\mathrm{orth}}$ is the reference per Remark~\ref{rem:psd_vs_orthant}, whereas Clarabel's diagonal-free solve on two near-null untreated splits differs by $0.02$--$0.03$).}
\end{tabular}%
}
\end{table}

\subsection{Public Crystal-Structure Contact Mapping and Multi-Reagent Co-Design}
\label{sec:exp4}

Using strict non-hydrogen heavy-atom coordinates from five public RCSB PDB mmCIF structures---holo \textit{V.~vulnificus} \textit{add} aptamer crystal structures \texttt{1Y26}~\cite{serganov2004structural} ($98.6\%$ construct identity across amplicon nt~$21$--$91$), \texttt{4TZX}~\cite{zhang2014dramatic}, and \texttt{5SWE}~\cite{stagno2017structures}, the HIV-1 RRE Stem~IIB crystal structure \texttt{4PMI}~\cite{jayaraman2014rna}, and the SARS-CoV-2 frameshifting pseudoknot \texttt{7LYJ}~\cite{jones2022crystal}---Experiment~4 programmatically imports every reported switching witness pair directly from the frozen Experiment~2 and Experiment~5 JSON receipts (\textit{add}: $(74,91)$, $(103,116)$, $(103,124)$, $(135,154)$; HIV-1 RRE: $(136,155)$, $(161,189)$) and aligns them onto each crystallized domain. On \textit{add}, the primary aptamer witness pair $(74,91)$ aligns onto homologous positions inside all three ligand-bound aptamer crystal constructs: residues $(66\mathrm{A}, 83\mathrm{G})$ in \texttt{1Y26} ($\mathrm{C1}'\text{--}\mathrm{C1}' = 55.32\,\text{\AA}$, minimum heavy-atom distance $51.43\,\text{\AA}$, noting a $\mathrm{C}\to\mathrm{G}$ sequence difference at \texttt{1Y26} residue $83\mathrm{G}$ relative to $\mathrm{C}$ in \texttt{4TZX}, \texttt{5SWE}, and the assayed construct), and $(66\mathrm{A}, 83\mathrm{C})$ in \texttt{4TZX} ($54.55\,\text{\AA}$ / $51.54\,\text{\AA}$) and \texttt{5SWE} ($55.17\,\text{\AA}$ / $51.42\,\text{\AA}$). This homologous-position structural comparison establishes wide spatial separation in the bound crystal constructs---consistent with, though static bound distances alone do not prove, long-range conformational coupling (and do not exclude closer proximity in unobserved alternative states or non-structural sources of covariance). The remaining \textit{add} expression-platform witnesses ($(103,116)$, $(103,124)$, $(135,154)$) lie downstream of the crystallized aptamer (amplicon nt~$21$--$91$), and both HIV-1 RRE witnesses ($(136,155)$, $(161,189)$) lie outside the $40$-nt Stem~IIB crystal \texttt{4PMI} (amplicon nt~$41$--$80$); canonical tertiary reference contacts in \texttt{1Y26} (recorded separately from Experiment~2 witnesses) measure $12.57\,\text{\AA}$ $\mathrm{C1}'\text{--}\mathrm{C1}'$ ($10.11\,\text{\AA}$ min-heavy) across the L2--L3 kissing-loop pair $(24\mathrm{A},51\mathrm{U})$ and $15.31\,\text{\AA}$ ($9.76\,\text{\AA}$ min-heavy) across the ligand-pocket/P1-stem pair $(47\mathrm{U},74\mathrm{U})$.

Finally, distinct from the homogeneous-rate exponential/binomial analytical surrogate in Theorem~\ref{thm:4}, we conducted a $504$-row \emph{influence-function SNR benchmark} for the stipulated finite-sample binomial mixture (Experiment~4, computing exact RT survival, exact discrete-convolution survivor-conditional truncation tails $P_{\mathrm{surv}}(\ge 10\%L)$, exact $Q_3$, and exact population influence-function variance $\Var(\psi_3)$ scaled by expected surviving depth across $36$ matched $(L, q_{\mathrm{RT}}, w)$ configurations, with $462/504$ rows passing the $P_{\mathrm{surv}}(\ge 10\%L) \le 5\%$ ceiling; scaling the influence variance by expected surviving depth serves as an asymptotic influence-function SNR benchmark $N_{\mathrm{grid}}(\mathrm{SNR}=5)$ rather than an exact finite-sample variance for the plug-in cumulant or a level/power occupancy-certification guarantee; Figure~\ref{fig:4}b). Across all $36/36$ matched configurations among the $462$ safe rows, dual four-base probing (DMS + 2A3/SHAPE) delivers a median $1.35\times$ optimal safe read-depth reduction over A/C-only DMS probing (range $0.90\times$--$2.06\times$). On the representative slice ($L=176, q_{\mathrm{RT}}=0.92, w=0.85$), an independent $20$-seed Monte Carlo cross-check ($N=200{,}000$ molecules/seed) places the exact closed-form $\mathrm{SNR}(Q_3)$ strictly inside the empirical interquartile range $[Q_{25}, Q_{75}]$ on $14/14$ ($100\%$) reagent--rate cells (median relative discrepancy $|\text{Exact} - \text{MC}_{\mathrm{med}}|/\text{Exact} = 0.58\%$, max $9.64\%$ at the lowest-SNR $\mu = 0.008$ cell). At the best sampled safe rates ($\mu^* = 0.070$ dual with $P_{\mathrm{surv}} = 1.68\%$ vs.\ $\mu^* = 0.095$ DMS-only with $P_{\mathrm{surv}} = 0.03\%$, both strictly inside the $5\%$ safety cap), dual probing achieves exact mean $\mathrm{SNR}(Q_3) = 38.15\sigma$ ($N_{\mathrm{grid}} = 1{,}718$; $20$-seed MC median $38.14\sigma$, IQR $[37.48, 38.51]$) versus $30.04\sigma$ ($N_{\mathrm{grid}} = 2{,}770$; MC median $29.91\sigma$, IQR $[29.41, 30.15]$). At fixed matched per-base rates $\mu \in [0.015, 0.035]$ well below the truncation cap, exact matched-$\mu$ depth ratios span $5.3\times$--$6.9\times$ ($383{,}188 \to 55{,}859$ at $\mu=0.015$; $87{,}634 \to 14{,}444$ at $\mu=0.025$; $34{,}028 \to 6{,}413$ at $\mu=0.035$), cleanly illustrating both regimes of Theorem~\ref{thm:4}.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig4_hiv1_rre_and_codesign.pdf}
\caption{\textbf{Viral HIV-1 RRE cross-compartment audit and Theorem~\ref{thm:4} multi-reagent probing co-design.} \textbf{a}, HIV-1 RRE simultaneous-UCB $\Fdnn$ SDP statistics (diagonal caps non-binding) across untreated control ($1.2\sigma$, null pass), intact virions ($4.3\sigma$, nominal tail score $p=0.005$ vs.\ full-read EM $\Delta\mathrm{BIC}=13.2$), living human CD4$^+$ T cells ($18.7\sigma$, second biological replicate $17.9\sigma$), \texttt{RREmutA} ($27.3\sigma$), and \texttt{RREmutB} ($7.6\sigma$, with unmutated $(\mathrm{C}136,\mathrm{A}155)$ not resolved at $Z_{\mathrm{neg}}=-0.62\sigma$). \textbf{b}, Experiment~4 $504$-design influence-function SNR benchmark comparing dual DMS+SHAPE vs.\ DMS-only benchmark depth $N_{\mathrm{grid}}(\mathrm{SNR}=5)$ and survivor-conditional truncation tail across modification rate $\mu$.}
\label{fig:4}
\end{figure}

\section{Discussion and Limitations}
\label{sec:discussion}

Our results show that single-molecule RNA chemical probing possesses a structured convex-geometric and tensor-algebraic geometry. Combining doubly nonnegative conic obstructions (Theorems~\ref{thm:1a}--\ref{thm:1d}), Laplace-frailty survival identities (Theorem~\ref{thm:2}), and scale-free triple-cumulant invariants (Theorems~\ref{thm:3a}--\ref{thm:3b}, Corollaries~\ref{cor:3c}--\ref{cor:3d}) yields population-exact diagnostics that separate heterogeneous dosing and archival left-truncation from focal mutually exclusive covariation, while also exposing where background mismatch, read selection, or finite-sample approximation limits inference. Note in particular a fundamental identifiability boundary: any two-state product-Bernoulli mixture admitting a Laplace-frailty representation---including proportional-hazard pairs at $q_i = 1$ ($\ln(1-p_i^{(2)})/\ln(1-p_i^{(1)}) = c > 0$) as well as two-site mixtures matched by a rigid-dose law with a zero-dose atom (for example, for $L = 2$, an equal mixture of $(0.2, 0.3)$ and $(0.6, 0.7)$ yields the exact same full two-site read distribution as $\frac{1}{6}\delta_0 + \frac{5}{6}\delta_{d_1}$ giving reactivities $(0.48, 0.60)$)---induces the identical full read distribution as $\mathcal{H}_0$ on those sites and is statistically indistinguishable, whereas populations violating Theorem~\ref{thm:2}'s isoreactivity monotonicity or static-pair independence identities (such as localized domain unfolding paired with a static reactive domain) exit $\Kdose$. Likewise, rejecting $\mathcal{H}_0$ serves as a heterogeneity diagnostic rather than proving a specific structural mechanism without matched background controls and independent structural evidence.

We highlight six explicit scope boundaries. First, Theorem~\ref{thm:1c} requires exact equivalence between the untreated control's joint background law and the treated library's conditional background law; for pre-RT lesions inducing RT dropoff, Part~2 bounds the deviation via the exact overlap expectation \eqref{eq:pre_rt_bound} and denominator-propagated bounds \eqref{eq:pre_rt_cov_unclip}--\eqref{eq:pre_rt_cov_clip}. Second, Theorem~\ref{thm:2} holds at $q_i = 1$ on $(a,1]$ with explicit dropoff and bounded-support discretization envelopes, while our Experiment~1 numerical benchmark is a bounded-rate ($k \in [0.001,10]$) finite-grid 1D Laplace-mixture survival-curve screen across nominal doses rather than an unbounded-rate continuous multi-site copula test. Third, on HIV-1 RRE, the public untreated control \texttt{8461rreUT} is an \textit{in vitro} gBlock library shared across cellular and virion assays; matched compartment-specific untreated libraries remain necessary before upgrading shared-control heterogeneity diagnostics to structural proofs. Fourth, on public DRACO \texttt{.mm} archives lacking paired untreated controls (distinct from Borovsk\'a et al.'s~\cite{borovska2026identification} two-hit DRACO window selection), the source study's documented preprocessing excluded reads exceeding a $10\%$ read-level edit-rate upper cutoff in both bacterial and human mutation maps~\cite{borovska2026identification}, whereas Experiment~3 applies only the lower L2O gate ($M_{-ij} \ge 2$) without reproducing the upstream read-level denominator or imposing a pair-safe upper leave-two-out cap; because Theorem~\ref{thm:1d} Part~3 establishes that an active inclusive upper cap (as well as correlated unsubtracted background errors) is a possible negative-covariance bias mechanism---and because in pre-depth-matching per-condition window receipts the retained-read $m\ge 4$ fraction ($N_{m\ge 4}/N_{\mathrm{span}}$) also rises on $23/24$ shared HEK293 transcripts upon ATP depletion ($28.0\% \to 34.2\%$)---live Experiment~3 results represent lower-truncation-adjusted contrasts in a $10\%$-filtered archival population with unresolved conformational attribution rather than certified single-structure null rejections or proof of ATP-depletion remodeling, and one-library-per-condition paired contrasts remain descriptive until pre-cap or focal-independent upper-filtered biological replicate libraries are analyzed. Fifth, our amplicon alignments are ungapped anchor- and mismatch-bounded reads (verified on synthetic single- and wide compensating-indel fixtures, while noting that short length-preserving micro-indels can map as substitution runs and common coordinate coverage does not establish outcome-independent read retention), and our empirical studentized block-bootstrap $p$-values are working-model nominal tail scores rather than non-asymptotic coverage theorems. Sixth, Corollary~\ref{cor:3c}'s mean-orthogonal weighting cancels dose variation strictly in the \emph{linear-dose} regime ($r_{Z,i}(D) = k_{Z,i}D$); under nonlinear exponential saturation $1-e^{-k_i D}$, signed mean-orthogonal weights can still produce nonzero $Q_{ABC}$ even under a rigid null, so live third-order $Q_3$ statistics serve as descriptive asymmetry and two-state model-check diagnostics rather than standalone proofs of two-state occupancy.

\section{Open Questions and Conjectures}
\label{sec:open}

\begin{openq}[Exact Matrix-Completion Characterization of L2O Covariances]
\label{oq:l2o_psd}
Theorem~\ref{thm:1d} proves exact entrywise FKG nonnegativity $C_{ij}^{\mathrm{L2O}} \ge 0$ for left-truncated archives, while Remark~\ref{rem:l2o_scope} notes that pair-specific conditioning measures $\tilde{\nu}_{ij}$ can differ non-negligibly across pairs under heavy-tailed dose mixtures. Under explicit selection-probability control bounding the total variation between $\tilde{\nu}_{ij}$ and a common reference measure $\tilde{\nu}_0$, does there exist a certified semidefinite relaxation enabling joint matrix-level conic testing and model-specification diagnostics (Remark~\ref{rem:psd_vs_orthant}) on archival $m \ge 2$ mutation maps without inflating null Type-I error?
\end{openq}

\begin{openq}[Exact Nonparametric Semidefinite Lower Bounds on RNA Conformational Multiplicity]
\label{oq:rank_k}
Corollary~\ref{cor:3d} rejects any positive rank-1 two-state covariance factorization via a negative triple-bridge product $Q_{AB}Q_{AC}Q_{BC} < 0$. Can higher-order Sherali--Adams / sum-of-squares moment relaxations jointly over $(C^{\mathrm{chem}}, T^{\mathrm{chem}}, Q^{(4),\mathrm{chem}})$ yield exact, dose-heterogeneity-immune lower bounds $K_{\min} \ge 3, 4, \dots$ on the number of coexisting RNA conformations without assuming a parametric mixture model?
\end{openq}

\begin{conj}[Universal Minimax Advantage of Balanced Dual-Reagent Probing]
\label{conj:dual}
For any RNA conformational switch whose mutually exclusive base-pairing spans at least three $\delta$-separated domains with unequal purine/pyrimidine composition, we conjecture that there exists a dual-reagent mixing fraction $\alpha^* \in (0,1)$ combining a high-survival base-selective probe (DMS) with a universal four-base probe (2A3/SHAPE) that strictly dominates both pure reagents in minimax triple-cumulant SNR under the exact RT-truncation constraint $\tau(\mu) \le 10^{-4}$.
\end{conj}

\section*{Data and code availability}
All datasets analyzed here are public and are cited in the text. The analysis code, execution logs, result files and raw-data checksums that reproduce the tables and figures are deposited with this paper on Zenodo as a replay archive.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}